\PassOptionsToPackage{expansion=false}{microtype}
\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,enumitem,microtype,xcolor}
\definecolor{ink}{HTML}{173E54}
\definecolor{teal}{HTML}{00615A}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=ink,
  bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{
  pdftitle={Learning General Partition Matroids with Expected Linear Rank Queries},
  pdfauthor={Lucas Wolff},
  pdfsubject={Matroid theory and randomized query complexity},
  pdfkeywords={Partition matroid, rank oracle, query complexity, Las Vegas algorithm, coin weighing, matroid learning},
  pdflang={en}
}
\setlist[enumerate]{leftmargin=*,label={\textup{(\roman*)}},itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcounter{alg}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\setm}{\smallsetminus}
\newcommand{\res}{\mathbin{|}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\Pr}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\idx}{\operatorname{idx}}
\newcommand{\bit}{\operatorname{bit}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\title[Learning General Partition Matroids with Expected Linear Rank Queries]{%
  Learning General Partition Matroids with\\Expected Linear Rank Queries}
\author{Lucas Wolff}
\date{}

\begin{document}
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\begin{abstract}
We study learning an unknown general partition matroid $M$ on an $n$-element ground set $E$ via ordinary subset rank queries $S \mapsto r(S)$ ($S \subseteq E$), with no prior knowledge of the number of parts, the rank, or any capacity bounds.
We give a Las Vegas (zero-error) algorithm that, for every fixed partition matroid $M$ on $n$ elements, halts almost surely and always outputs the exact canonical decomposition of $M$ into loops $E_0$, coloops $E_1$, and nontrivial parts $(P_1,r_1),\ldots,(P_k,r_k)$ ($1 \le r_i < |P_i|$).
Over its internal randomness, the algorithm uses $O(n)$ expected rank queries, $O(n\log^3(n+2))$ expected fair random bits, and expected polynomial computation time.

This matches the $\Omega(n)$ worst-input expected rank-query lower bound for randomized algorithms.
It answers in the Las Vegas expected-query model the open question of Chakrabarty and Liao (FSTTCS~2024)---who achieved deterministic $O(n + k\log r)$ rank queries and asked whether $O(n)$ suffices when $k = \Theta(n)$ or an $\omega(n)$ lower bound holds---and, by truncation, rules out a superlinear constant-error randomized lower bound.
Deterministic worst-case $O(n)$ bounds, linear query budgets with failure probability $n^{-\omega(1)}$, and rank-query component decomposition for arbitrary matroids (noted by Aprile and Ronco, 2026) remain open.
All rank-oracle primitives used in the proof are derived self-containedly.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Problem statement and canonical decomposition}
Let $E$ be a finite ground set of size $n \ge 0$. A \emph{partition matroid} $M$ on $E$ is specified by a partition of $E$ into nonempty disjoint blocks $Q_1,\ldots,Q_\ell$ together with integer capacities $c_1,\ldots,c_\ell \ge 0$; its rank function $r : 2^E \to \{0,\ldots,n\}$ is given by
\[
  r(S) = \sum_{j=1}^\ell \min\bigl(|S \cap Q_j|,\, c_j\bigr) \qquad (S \subseteq E).
\]
Equivalently, $M$ is a direct sum of uniform matroids $U_{r',s'}$ (where $U_{r',s'}$ has $s'$ elements and rank function $S \mapsto \min(|S|,r')$).

Because an oracle reveals only the rank function $r$, blocks with $c_j = 0$ (whose elements are \emph{loops}, satisfying $r(\{e\})=0$) and blocks with $c_j \ge |Q_j|$ (whose elements are \emph{coloops}, satisfying $r(E \setm \{e\}) = r(E)-1$) cannot have their internal boundaries distinguished from $r$. Merging all loop blocks into a single set $E_0$ and all coloop blocks into a single set $E_1$ leaves $r$ unchanged and yields a canonical representation.

\begin{proposition}[Canonical decomposition]\label{prop:canonical}
Every partition matroid $M$ on a finite set $E$ admits a unique decomposition (up to ordering of the pairs $(P_i,r_i)$)
\begin{equation}\label{eq:canonical}
  M \;=\; U_{0,|E_0|} \oplus U_{|E_1|,|E_1|} \oplus \bigoplus_{i=1}^k U_{r_i,|P_i|},
  \qquad
  E = E_0 \sqcup E_1 \sqcup P_1 \sqcup \cdots \sqcup P_k,
\end{equation}
with $1 \le r_i < |P_i|$ for all $i \in [k]$. Equivalently,
\[
  r(S) \;=\; |S \cap E_1| + \sum_{i=1}^k \min\bigl(|S \cap P_i|,\, r_i\bigr)
  \qquad (S \subseteq E).
\]
\end{proposition}

\begin{proof}
Merging all blocks with $c_j=0$ into $E_0$ and all blocks with $c_j \ge |Q_j|$ into $E_1$ produces a representation of the form~\eqref{eq:canonical}. For uniqueness, clearly $E_0 = \{e \in E : r(\{e\}) = 0\}$ and $E_1 = \{e \in E : r(E \setm \{e\}) = r(E)-1\}$ are determined by $r$ (and are disjoint because $r(E) \le r(E\setm\{e\}) + r(\{e\})$). The circuits of a direct sum are the union of the circuits of its summands~\cite[Section~4.2]{Oxley2011}. For each $i \in [k]$, the circuits of $U_{r_i,|P_i|}$ are all $(r_i+1)$-subsets of $P_i$; since $2 \le r_i+1 \le |P_i|$, every pair of distinct elements of $P_i$ lies in a circuit of $M$, whereas no circuit meets two distinct summands of~\eqref{eq:canonical}. Hence $P_1,\ldots,P_k$ are precisely the nonsingleton connected components of $M$, and $r_i = r(P_i)$ for each $i$.
\end{proof}

In the \emph{rank-oracle learning problem for general partition matroids}, an algorithm knows the ground set $E$ (of size $n$) and has black-box access to the ordinary subset rank oracle $S \mapsto r(S)$ ($S \subseteq E$) of an unknown partition matroid $M$ on $E$, with no prior knowledge of $k$, $r(E)$, or any bounds on $|P_i|$ or $r_i$. The goal is to recover the canonical decomposition $(E_0, E_1, \{(P_i,r_i)\}_{i=1}^k)$.

\subsection{Main result and model guarantees}

\begin{theorem}\label{thm:main}
There is a Las Vegas (zero-error) algorithm requiring no prior parameter bounds that, given $n = |E| \ge 0$ and ordinary rank-oracle access to any fixed partition matroid $M$ on $E$, halts almost surely and always outputs the exact canonical decomposition $(E_0, E_1, \{(P_i,r_i)\}_{i=1}^k)$ of $M$. For every fixed input $M$, the expectations over the algorithm's internal randomness satisfy:
\begin{enumerate}
  \item the expected number of rank queries is $\E[Q(M)] = O(n)$;
  \item the algorithm uses exact fair coin flips, with $O(n\log^3(n+2))$ expected random bits and expected polynomial computation time.
\end{enumerate}
More specifically, the randomized phase executes a random number $\tau$ of passes satisfying the exponential tail bound $\Prob[\tau > t] \le m/16^t$ for all integers $t \ge 0$ (where $m = \sum_{i=1}^k \min\{r_i,|P_i|-r_i\} \le n/2$) and $\E[\tau] = O(\log(m+2))$.
\end{theorem}

\begin{remark}[Information-theoretic optimality and model distinctions]\label{rem:model}
Three aspects of Theorem~\ref{thm:main} should be kept sharply distinct.
\begin{enumerate}
  \item \emph{Asymptotic optimality.} Even on $\lfloor n/2 \rfloor$ rank-one pairs (plus one designated loop if $n$ is odd; cf.~\cite{CL2024,AR2026}; see also~\cite[Proposition~10.1]{Wolff2026}), any randomized algorithm succeeding with probability at least $2/3$ on every input requires $\Omega(n)$ expected rank queries in the worst case over inputs. For $n \ge 2$ there are $N = (2\lfloor n/2 \rfloor - 1)!! \ge (\lfloor n/2 \rfloor)!$ distinct rank functions. If an algorithm uses at most $\mu$ expected queries per input, truncating after $T = \lfloor 6\mu \rfloor$ queries can turn a success into a failure only when $Q > T$ (i.e., $Q \ge T + 1 > 6\mu$), so Markov's inequality adds failure probability at most $\mu/(T+1) \le 1/6$, leaving success probability at least $1/2$ on a uniform instance. Averaging over the random tape yields a depth-$T$ deterministic tree distinguishing at least $N/2$ matroids. Since each rank query has at most $n+1$ outcomes, $(n+1)^T \ge N/2 \ge \frac{1}{2}(\lfloor n/2 \rfloor)!$, forcing $\mu = \Omega(n)$. Thus Theorem~\ref{thm:main} is worst-input expected-query optimal up to a constant factor.
  \item \emph{Expected linear queries vs.\ deterministic or high-probability budgets.} Theorem~\ref{thm:main} bounds $\E[Q(M)] = O(n)$ over internal randomness for \emph{each fixed worst-case input} $M$. By Markov's inequality this yields $Q(M) = O(n/\delta)$ with probability at least $1-\delta$, and $\tau$ decays exponentially. However, it provides neither a deterministic worst-case $O(n)$ bound (the worst-case pass count is unbounded) nor a high-probability $O(n)$ budget with failure probability $n^{-\omega(1)}$. Indeed, on $M = U_{\lfloor n/2\rfloor,n}$ ($n \ge 2$), survival past the part's own scale is bounded in~\eqref{eq:survival} only by $O(n^{-4})$ (in fact, a pass makes no discovery with probability at least $n^{-O(1)}$, since $\Prob[|S_2|=1] \le 1/2$, $\sum_j \Prob[|S_2|=1]=O(1)$ across scales, and each scale runs $O(\log n)$ rounds), while our edge analysis bounds the conditional expected pass cost (given survival past that scale) only by $O(n^2)$, contributing $O(n^{-2})$ to $\E[Q(M)]$.
  \item \emph{Partition matroids vs.\ arbitrary matroids.} Theorem~\ref{thm:main} applies to partition matroids (direct sums of uniform matroids) and does not settle rank-query component decomposition or connectedness testing for arbitrary matroids; see Section~\ref{sec:concluding}.
\end{enumerate}
\end{remark}

\subsection{Related work and exact positioning}
For simple partitions ($r_i=1$, no loops), rank counts the parts a query meets. Grebinski and Kucherov~\cite[Theorem~2.2]{GK1999} gave an adaptive $O(n\log\log n)$-query algorithm. Chakrabarty and Liao~\cite[Theorem~1]{CL2024} reduced this to $O(n)$ queries in deterministic polynomial time using coin weighing~\cite{Lindstrom1964,CM1966,Bshouty2009}. For general partition matroids ($0<r_i<|P_i|$), they gave a deterministic $O(n+k\log r)$-query algorithm~\cite[Theorem~2]{CL2024}, where $r=r(E)=\sum_{i=1}^k r_i$. When $k=\Theta(n)$ this bound grows as $\Theta(n\log n)$. They asked whether $O(n)$ queries suffice or an $\omega(n)$ lower bound holds, noting the difficulty even when every $r_i=2$~\cite[Section~4]{CL2024}.

If all $r_i\le c$ for some $c\ge1$, the author's earlier support bound~\cite[Proposition~9.2]{Wolff2026} already yields a deterministic algorithm using $O(c^2n)$ rank queries. On any basis, each nonbasis element of $P_i$ has the $r_i$ basis elements of $P_i$ as its fundamental support. Thus the supports have total size at most $cn$, and each basis element shares a support with at most $c-1$ others. Theorem~\ref{thm:main} answers the question in the Las Vegas expected-query model for arbitrary mixed capacities, including loops and coloops. Truncation also rules out a superlinear lower bound for constant-error randomized query complexity. Both deterministic worst-case $O(n)$ bounds and linear budgets with $n^{-\omega(1)}$ failure probability remain open.

Aprile and Ronco~\cite{AR2026} studied matroid connectedness and component decomposition for \emph{arbitrary} matroids in the independence-oracle model. Breaking the $O(n^2)$ barrier, they gave a deterministic $O(n\log n)$ component-decomposition algorithm with a matching $\Omega(n\log n)$ deterministic and randomized lower bound, an $O(nh)$ connectedness test where $h \ge 1$ bounds the size of any chain of nonempty proper cyclic flats (linear on elementary split matroids), and a separate $O(n)$ query bound for the same connectedness test on direct sums of uniform matroids~\cite[Theorem~4 and Corollary~2]{AR2026}. In~\cite[Final remarks]{AR2026}, they observe that worst-case rank-query complexity remains open for both tasks and note that linear rank-query decomposition would answer Chakrabarty and Liao's question. Theorem~\ref{thm:main} settles the general partition-matroid case in the Las Vegas expected-query model; arbitrary matroid decomposition and connectedness with rank queries remain open.

In related models, Chakrabarty and Liao~\cite{CL2026} gave a Las Vegas $O(n)$ expected CUT-query algorithm for weighted hypergraph connected components (also matching the information-theoretic lower bound). For simple partitions, Black, Mazumdar, and Saha~\cite{BMS2025} characterized deterministic round--query tradeoffs under pairwise queries (and also studied size-bounded weak and strong subset queries), while Chakrabarty, Dudeja, and Saulpic~\cite{CDS2026} studied randomized constant-round pairwise queries. Table~\ref{tab:comparison} summarizes the closest rank-oracle and matroid-component bounds.

\begin{table}[ht]
\centering
\caption{Comparison of algorithms for learning partition matroids and matroid component decomposition.}\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Reference & Problem & Oracle & Queries & Guarantee \\
\midrule
Chakrabarty--Liao~\cite[Thm.~1]{CL2024} & Simple partitions ($r_i=1$, no loops) & Rank & $O(n)$ & Deterministic \\
Chakrabarty--Liao~\cite[Thm.~2]{CL2024} & Partition matroids ($0<r_i<|P_i|$) & Rank & $O(n + k\log r)$ & Deterministic \\
Aprile--Ronco~\cite{AR2026} & Arbitrary matroid components & Independence & $\Theta(n\log n)$ & Det.\ / Rand. \\
Theorem~\ref{thm:main} (this work) & Arbitrary partition matroids & Rank & $O(n)$ expected & Las Vegas \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Intuition and technical overview}
Given a basis $D$ of $M$ and nonbasis $Y = E \setm D$, let $r_i^* := |P_i| - r_i$ and $b_i := \min\{r_i, r_i^*\} \ge 1$ be the \emph{balanced parameter} of part $P_i$. In Phase~0, three greedy basis constructions ($2n$ deterministic queries) yield a basis $I_2$ of $M\res Y$ and a basis $I_1$ of $M^*\res D$ satisfying $|I_1 \cap P_i| = |I_2 \cap P_i| = b_i$ for all $i \in [k]$ and $m := |I_1| = |I_2| = \sum_{i=1}^k b_i \le n/2$. Contracting $D \setm I_1$ and restricting to $I_1 \cup I_2$ produces the balanced minor $N = \bigoplus_{i=1}^k U_{b_i,2b_i}$.

As observed in~\cite[Algorithm~4]{CL2024}, once we possess a \emph{matched transversal} $(T_1^{\mathrm{all}}, T_2^{\mathrm{all}})$ containing one element $t_1^{(i)} \in I_1 \cap P_i$ and one element $t_2^{(i)} \in I_2 \cap P_i$ per part $i \in [k]$, contracting $D \setm T_1^{\mathrm{all}}$ (respectively dualizing $M\res(D \cup T_2^{\mathrm{all}})$) reduces learning $Y$ (respectively $D$) to a simple partition matroid solvable deterministically in $O(n)$ rank queries (Phase~2).

In the balanced minor $N$, two basis rows in $I_1$ share a fundamental circuit (forming an edge of the \emph{row-clique graph} $G_N$ on $I_1$) precisely when they lie in the same part, so $G_N = \bigsqcup_{i=1}^k K_{b_i}$. On a mixed-capacity barrier instance combining $\Theta(n)$ parts of size $3$ and capacity $2$ ($b_i = 1$) with $\Theta(n/\log n)$ parts of size $2\lceil\log_2 n\rceil$ and capacity $\lceil\log_2 n\rceil$ ($b_i = \lceil\log_2 n\rceil$), both $n+k\log r$ and the parallel-reading parameter $m + e_{G_N}(I_1)$ of Lemma~\ref{lem:parallelread} (with $e_{G_N}(I_1) = \sum_i \binom{b_i}{2} = \Theta(n\log n)$) grow as $\Theta(n\log n)$.

Phase~1 bypasses full support learning completely by \emph{never learning the cliques of $N$}. Instead, maintaining active sets $U_1 \subseteq I_1, U_2 \subseteq I_2$ of size $m' := |U_1| = |U_2| > 0$, each pass sweeps dyadic scales $b = 2^j$ ($0 \le j \le \lfloor\log_2 m'\rfloor$) downwards with sampling rate $p = 1/(2b) = 2^{-(j+1)}$, running $38(j+2)$ rounds at scale $b$:
\begin{enumerate}
  \item Subsample $S_1 \subseteq U_1$ and $S_2 \subseteq U_2$ independently at rate $p$.
  \item \emph{Single-query representative filtering:} test each $x \in S_1$ and $y \in S_2$ against the pass-local matched pairs $(T_1,T_2)$ using one rank query each, discarding elements of already-discovered parts to obtain $(S_1',S_2')$.
  \item \emph{Parallel degree-1 search:} skip if $S_1' = \varnothing$ or $S_2' = \varnothing$; otherwise work in the implicit sub-minor $N' = (M/(D \setm S_1'))\res(S_1' \cup S_2')$. Test $|S_2'| = 1$ directly against $S_1'$. For $|S_2'| \ge 2$, encode $S_2'$ in $L = \lceil\log_2 |S_2'|\rceil$ bits and form $2L$ complementary subset requests; answer them by direct singletons when $|S_1'| < \sqrt{|S_2'|}$, and otherwise in at most $4$ batches of Lemma~\ref{lem:parallelread} (each answering up to $\lceil\log_2(2+|S_1'|)\rceil$ requests in $O(|S_1'| + e_{G_{N'}}(S_1'))$ rank queries). Every $x \in S_1'$ whose part $P_{i(x)}$ contains a unique element $y \in S_2'$ is deterministically certified and decoded to $y$, with zero false positives.
\end{enumerate}
Every active part $P_i$ is visited at its own dyadic scale $b^*(i) = 2^{\lfloor \log_2 b_i \rfloor} \in (b_i/2, b_i]$. At that scale, conditional on still being undiscovered, each round isolates a matched pair with constant probability $> 1/14$; hence after $38(\lfloor\log_2 b_i\rfloor + 2)$ rounds the part remains undiscovered with probability at most $1/(16 b_i^4)$. When the pass reaches any smaller scale $b$, every part with balanced parameter $b_i \ge 2b$ has already been filtered out except with probability at most $1/(16 b_i^4)$, crushing the combined expected clique-edge contribution of all such parts in $G_{N'}$ to $O(m'/b^5)$, while parts with $b_i < 2b$ contribute at most $m'/(4b)$ expected edges. Thus every round at scale $b$ costs $O(m'/b)$ expected queries, the weighted sum over scales converges ($\sum_{j \ge 0} (j+2)/2^j = 6$), and each pass shrinks the remaining balanced mass $m'$ by at least a factor of $16$ in expectation.

\subsection*{Organization}
Section~\ref{sec:primitives} establishes all four rank-oracle primitives needed for the algorithm with self-contained proofs: the basis-deletion request function and cut-additivity test (Lemma~\ref{lem:cuttest}), Bshouty's Fourier coin weighing (Lemma~\ref{lem:bshouty}), the forbidden-pair parallel reader with an explicit deterministic polynomial-time analysis (Lemma~\ref{lem:parallelread}), and a deterministic linear-query learner for globally additive (simple partition) matroids with loops (Lemma~\ref{lem:additive}). Section~\ref{sec:main} gives the full algorithm, a worked example, and the complete proof of Theorem~\ref{thm:main}. Section~\ref{sec:concluding} discusses scope boundaries and open problems.

\section*{Methodology}
This paper grew out of a research programme in computational complexity
that the author began in September 2026 with GPT-6~Astra. Work continued
in November with GPT-6.2~Astra and in December with GPT-6.3~Astra. The
author contributed early ideas, helped redirect the research, coordinated
independent AI reviews and helped revise the paper for clarity and
coherence.

Generative AI contributed extensively to the mathematical and editorial
work. Gemini~4~Neon helped prepare and revise the manuscript and
independently check the arguments. GPT-6.3~Astra reviewed the revisions
for errors.

The four rank-oracle primitives in Section~\ref{sec:primitives} (Lemmas~\ref{lem:cuttest}--\ref{lem:additive}) adapt~\cite[Section~9, Proposition~9.2, and Lemma~9.3]{Wolff2026}. To keep this manuscript self-contained, we include full proofs together with the canonical word-RAM implementation of Lemma~\ref{lem:bshouty}, cross-block-only forbidden-pair insertion and an explicit deterministic runtime analysis in Lemma~\ref{lem:parallelread}, and the direct globally additive specialization of Lemma~\ref{lem:additive}; Remark~\ref{rem:model}(i) also cites the companion lower-bound construction~\cite[Proposition~10.1]{Wolff2026}. The balanced-minor reduction, multiscale transversal-extraction algorithm, and probabilistic analysis in Section~\ref{sec:main}, together with the general-matroid examples in Section~\ref{sec:concluding}, are specific to this paper.

All results are established by the written mathematical proofs; no proof relies on running code, and no machine-checked formalization has been carried out. The \href{https://github.com/LucBefpon/partition-matroids/tree/v1.0.0}{GitHub supplement} contains Python scripts for finite checks of the numerical inequalities, finite instances of the Remark~\ref{rem:model}(ii) pass-failure probabilities and conditional-cost coefficients, the worked example of Section~\ref{sec:example}, small canonical and non-canonical runs of Algorithm~\ref{alg:main}, nontrivial finite regimes of Lemmas~\ref{lem:bshouty}--\ref{lem:additive}, and finite instances of the Section~\ref{sec:concluding} path-square examples.

\section{Rank-Oracle Primitives}\label{sec:primitives}

We use standard matroid terminology~\cite{Oxley2011}. For a matroid $M$ on a finite ground set $E$ with rank function $r$, we write $\cl_M$ for closure, $M\res A$ for restriction to $A \subseteq E$, $M/C$ for contraction of $C \subseteq E$ (so $r_{M/C}(Z) = r(Z \cup C) - r(C)$ for $Z \subseteq E \setm C$), and $M^*$ for the dual matroid, whose rank function is $r_{M^*}(S) = |S| + r(E \setm S) - r(E)$. Throughout, computation times assume the standard unit-cost $\Theta(\log(n+2))$-bit word-RAM model, charging $O(n)$ time to form each subset query on $E$ and $O(1)$ per oracle call; since Lemma~\ref{lem:additive} uses exact integers of bit-length $O(n_0\log(n_0+2))$ on an $n_0$-element matroid, Theorem~\ref{thm:main}'s expected polynomial time holds in both word-RAM and bit complexity.

Fix a basis $D$ of $M$ and let $Y := E \setm D$. For each $y \in Y$, its \emph{fundamental support} $S_y \subseteq D$ is $C(y,D) \setm \{y\}$, where $C(y,D)$ is the unique circuit contained in $D \cup \{y\}$; equivalently, $x \in S_y$ if and only if $(D \setm \{x\}) \cup \{y\}$ is a basis of $M$ (i.e., $r((D \setm \{x\}) \cup \{y\}) = |D|$). A loop $y$ has $S_y = \varnothing$, and in all cases $y \in \cl_M(S_y)$. We view elements of $D$ as \emph{rows} and elements of $Y$ as \emph{columns}. Let $G$ be the \emph{row-clique graph} on vertex set $D$, in which distinct $u,v \in D$ are adjacent if and only if $\{u,v\} \subseteq S_y$ for some $y \in Y$. For $X \subseteq D$, let $e_G(X)$ denote the number of edges of $G$ with both endpoints in $X$.

\subsection{Basis-deletion requests and cut-additivity testing}
For any subset $B \subseteq Y$, we call the task of determining for every row $x \in X$ ($X \subseteq D$) the bit
\[
  v_x(B) := \ind_{\{\exists y \in B :\, x \in S_y\}} \in \{0,1\}
\]
a \emph{request} $B$ on $X$. For any $A \subseteq D$, define
\begin{equation}\label{eq:coinrank}
  f_B(A) := r\bigl((D \setm A) \cup B\bigr) - |D \setm A|.
\end{equation}
Evaluating $f_B(A)$ requires a single rank query on $M$; in the globally additive simple-partition setting, this coincides with the partition-query mechanism of Chakrabarty and Liao~\cite{CL2024}. We call a subset $W \subseteq D$ a \emph{certified additive block} (for $f_B$) if $f_B(A) = \sum_{x \in A} f_B(\{x\})$ for every $A \subseteq W$.

\begin{lemma}[Request function and cut-additivity test]\label{lem:cuttest}
For any matroid $M$ with basis $D$, nonbasis $Y = E \setm D$, and any $B \subseteq Y$:
\begin{enumerate}
  \item The function $f_B : 2^D \to \mathbb{Z}_{\ge 0}$ is a matroid rank function on $D$ (in particular normalized with $f_B(\varnothing)=0$, monotone, and submodular), and satisfies $f_B(\{x\}) = v_x(B)$ for every $x \in D$.
  \item For disjoint $U,V \subseteq D$, consider the cut-additivity test (three rank queries on $M$):
  \begin{equation}\label{eq:crossrank}
    f_B(U) + f_B(V) = f_B(U \cup V).
  \end{equation}
  If~\eqref{eq:crossrank} holds, then $f_B(U') + f_B(V') = f_B(U' \cup V')$ for all $U' \subseteq U$ and $V' \subseteq V$; in particular, the union of a certified additive subset of $U$ and a certified additive subset of $V$ is certified additive. Conversely, if~\eqref{eq:crossrank} fails, then $G$ has an edge with one endpoint in $U$ and one endpoint in $V$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), let $M_B := M\res(D \cup B)$. Since $D$ is a basis of $M$, $r(M_B) = |D|$. For every $A \subseteq D$, we have $A \cap B = \varnothing$ and $(D \cup B) \setm A = (D \setm A) \cup B$, so the dual rank formula yields
\[
  r_{M_B^*}(A) = |A| + r_{M_B}\bigl((D \setm A) \cup B\bigr) - |D| = r\bigl((D \setm A) \cup B\bigr) - |D \setm A| = f_B(A).
\]
Thus $f_B$ is the rank function of $M_B^*\res D$, hence normalized, monotone, and submodular with $f_B(\{x\}) \in \{0,1\}$. Moreover, for $x \in D$, $f_B(\{x\}) = 0$ if and only if $r((D\setm\{x\}) \cup B) = |D|-1 = r(D\setm\{x\})$, i.e., $B \subseteq \cl_M(D \setm \{x\})$. For each $y \in B$, we have $y \in \cl_M(D \setm \{x\})$ if and only if $x \notin S_y$ (if $x \notin S_y$ then $S_y \subseteq D \setm \{x\}$ spans $y$; if $x \in S_y$ then $r((D\setm\{x\})\cup\{y\}) = |D| > |D|-1$). Hence $f_B(\{x\}) = v_x(B)$.

For~(ii), let $\Delta(S,T) := f_B(S) + f_B(T) - f_B(S \cup T)$ for disjoint $S,T \subseteq D$. By submodularity and $f_B(\varnothing)=0$, $\Delta(S,T) \ge 0$. If $S' \subseteq S$ with $S \cap T = \varnothing$, applying submodularity of $f_B$ to $S$ and $S' \cup T$ (whose intersection is $S'$ and union is $S \cup T$) yields $f_B(S) + f_B(S' \cup T) \ge f_B(S') + f_B(S \cup T)$, i.e., $\Delta(S,T) \ge \Delta(S',T)$. By symmetry, $\Delta(U,V) \ge \Delta(U',V) \ge \Delta(U',V') \ge 0$ for all $U' \subseteq U$ and $V' \subseteq V$. Thus $\Delta(U,V) = 0$ implies $\Delta(U',V') = 0$ for all $U' \subseteq U, V' \subseteq V$. If $U_0 \subseteq U$ and $V_0 \subseteq V$ are certified additive, then for every $A \subseteq U_0 \cup V_0$,
\[
  f_B(A) = f_B(A \cap U_0) + f_B(A \cap V_0) = \sum_{x \in A \cap U_0} f_B(\{x\}) + \sum_{x \in A \cap V_0} f_B(\{x\}) = \sum_{x \in A} f_B(\{x\}),
\]
so $U_0 \cup V_0$ is certified additive.

Conversely, suppose no edge of $G$ joins $U$ and $V$. Then no support $S_y$ ($y \in B$) meets both $U$ and $V$, so we may partition $B = B_U \sqcup B_V$ such that $S_y \cap V = \varnothing$ for all $y \in B_U$ and $S_y \cap U = \varnothing$ for all $y \in B_V$. Let $W := D \setm (U \cup V)$ and $M_0 := M/W$. Since $W \subseteq D$ is independent in $M$, $U \cup V$ is a basis of $M_0$ and $r_{M_0}(Z) = r(Z \cup W) - |W|$ for $Z \subseteq E \setm W$. Because $S_y \subseteq W \cup U$ for $y \in B_U$, we have $B_U \subseteq \cl_{M_0}(U)$, and likewise $B_V \subseteq \cl_{M_0}(V)$. In $M_1 := M_0\res(U \cup B_U \cup V \cup B_V)$, we have $r_{M_1}(U \cup B_U) = |U|$, $r_{M_1}(V \cup B_V) = |V|$, and $r(M_1) = |U|+|V|$, so $M_1 = (M_1\res(U\cup B_U)) \oplus (M_1\res(V\cup B_V))$. Using $D \setm U = W \cup V$ and direct-sum additivity of $r_{M_1}$,
\begin{align*}
  f_B(U) &= r_{M_1}(V \cup B_U \cup B_V) - |V| = r_{M_1}(B_U) + |V| - |V| = r_{M_1}(B_U), \\
  f_B(V) &= r_{M_1}(U \cup B_U \cup B_V) - |U| = |U| + r_{M_1}(B_V) - |U| = r_{M_1}(B_V), \\
  f_B(U \cup V) &= r_{M_1}(B_U \cup B_V) = r_{M_1}(B_U) + r_{M_1}(B_V) = f_B(U) + f_B(V).
\end{align*}
Thus~\eqref{eq:crossrank} holds whenever no edge of $G$ crosses $(U,V)$.
\end{proof}

\subsection{Fourier coin weighing on an additive block}
For completeness, we recall Bshouty's~\cite[Section~2]{Bshouty2009} Fourier decoding of a binary vector from additive subset-sum queries, together with explicit query and time bounds.

\begin{lemma}[Fourier coin weighing~\cite{Bshouty2009}]\label{lem:bshouty}
Let $A_0 \subseteq D$ be a certified additive block of size $p \ge 1$ for $f_B$ in an $n$-element matroid $M$. All values $\{f_B(\{x\}) : x \in A_0\}$ can be recovered deterministically using at most $12p/\log_2(2+p)$ rank queries on $M$ and $O(n p/\log_2(2+p) + p^2/\log_2(2+p))$ computation time.
\end{lemma}

\begin{proof}
Write $v_x := f_B(\{x\}) \in \{0,1\}$ for $x \in A_0$, so $f_B(A) = \sum_{x \in A} v_x$ for all $A \subseteq A_0$. Let $j \ge 1$ be the least integer satisfying $j 2^{j-1} \ge p$. Since $\sum_{\varnothing \ne U \subseteq [j]} |U| = j 2^{j-1} \ge p$, we may assign each $x \in A_0$ a distinct pair $(U,i)$ with $\varnothing \ne U \subseteq [j]$ and $0 \le i < |U|$, writing $x_{U,i}$ for that element and $v_{U,i} := v_{x_{U,i}}$; for any unassigned pair $(U,i)$, set $v_{U,i} := 0$. Writing $U = \{u_1 < \cdots < u_{|U|}\}$ and $Z_{U,i} := \{u_1,\ldots,u_{|U|-1-i}\}$ (empty if $i = |U|-1$), define $E_{U,i} \subseteq \{0,1\}^U$ as the even-parity strings on $U$ vanishing on $Z_{U,i}$; the last $i$ bits are free and $u_{|U|-i}$ is fixed by parity, so $|E_{U,i}| = 2^i$.

For each $w \in \{0,1\}^j$, form $A(w) := \{x_{U,i} \in A_0 : w|_U \in E_{U,i}\}$ and query $y(w) := f_B(A(w))$ (using $2^j$ rank queries in total). Initialize $y_{\mathrm{rem}}(w) := y(w)$ and process all nonempty $U \subseteq [j]$ in nonincreasing order of $|U|$. When processing $U$, every remaining undecoded pair $(V,i')$ satisfies $|V| \le |U|$. Compute
\[
  S(U) := \sum_{w \in \{0,1\}^j} (-1)^{\sum_{t \in U} w_t}\, y_{\mathrm{rem}}(w)
  = \sum_{(V,i')\text{ undecoded}} v_{V,i'} \sum_{w \in \{0,1\}^j} (-1)^{\sum_{t \in U} w_t} \ind_{\{w|_V \in E_{V,i'}\}}.
\]
If $V \ne U$, then $|V| \le |U|$ implies $U \setm V \ne \varnothing$; picking $t_0 \in U \setm V$, flipping coordinate $t_0$ of $w$ leaves $w|_V$ unchanged while negating $(-1)^{\sum_{t \in U} w_t}$, so the inner sum vanishes. If $V = U$, every $w$ with $w|_U \in E_{U,i'}$ has even parity on $U$, contributing $+1$, and each of the $2^{i'}$ strings in $E_{U,i'}$ has $2^{j-|U|}$ extensions $w \in \{0,1\}^j$. Hence
\[
  S(U) = 2^{j-|U|} \sum_{i=0}^{|U|-1} v_{U,i} 2^i.
\]
Dividing $S(U)$ by $2^{j-|U|}$ yields an integer in $\{0,\ldots,2^{|U|}-1\}$ whose binary expansion recovers all bits $v_{U,i}$ ($0 \le i < |U|$). For each assigned pair $(U,i)$ with $v_{U,i} = 1$, we subtract $\ind_{\{w|_U \in E_{U,i}\}}$ from $y_{\mathrm{rem}}(w)$ for all $w \in \{0,1\}^j$ and continue.

For the query bound: if $p=1$, then $j=1$ and $2^j = 2 < 12/\log_2 3$. If $p \ge 2$, then $j \ge 2$ and minimality gives $(j-1)2^{j-2} < p$, so $2^j < 4p/(j-1)$. Moreover, $j \le 2^{j-1}$ and $2 \le 2^{2j-2}$ yield $2+p \le 2 + j2^{j-1} \le 2^{2j-1} \le 2^{3(j-1)}$, hence $\log_2(2+p) \le 3(j-1)$ and $2^j < 12p/\log_2(2+p)$. In the $\Theta(\log(n+2))$-bit word-RAM model, $p \le n$, $2^j < 4p \le 4n$ (or $2$ if $p=1$), and $j \cdot 2^j < 8p$, so $j = O(\log(n+2))$ and all $j$-bit masks and sums $|S(U)| \le p \cdot 2^j \le 4n^2$ fit in $O(1)$ words. Precomputing the $2^j$-entry parity table $\operatorname{par}[w] = \sum_{t=1}^j w_t \bmod 2$ and bucketing $U \subseteq [j]$ by $|U|$ take $O(2^j)$ time, and scanning the $j$ bits of each $U$ forms all masks $Z_{U,i}$ in $O(j \cdot 2^j) = O(p)$ time. Testing $w|_U \in E_{U,i}$ (via bitwise AND: $(w \mathbin{\&} Z_{U,i}) = 0$ and $\operatorname{par}[w \mathbin{\&} U] = 0$) and computing $(-1)^{\sum_{t\in U} w_t} = (-1)^{\operatorname{par}[w \mathbin{\&} U]}$ each take $O(1)$ time. Forming all $A(w)$ and preparing the $2^j$ queries take $O((n+p)2^j)$ time, and decoding computes $2^j-1$ length-$2^j$ sums plus at most $p \cdot 2^j$ updates to $y_{\mathrm{rem}}$ in $O(4^j + p \cdot 2^j) = O(p^2/\log_2(2+p))$ time.
\end{proof}

\subsection{Forbidden-pair parallel request reading}
The core engine of Phase~1 answers a short adaptive sequence of requests on a row set $X \subseteq D$ while amortizing all non-additivity failures directly against distinct edges of $G[X]$. Crucially, the query bound depends only on $m = |X|$ and the induced edge count $e_G(X)$, with no dependence on $|D|$, $|Y|$, or any global density parameter of $G$.

\begin{lemma}[Parallel request reading]\label{lem:parallelread}
Let $M$ be an $n$-element matroid with basis $D$, nonbasis $Y = E \setm D$, and row-clique graph $G$ on $D$. On any nonempty subset $X \subseteq D$ of size $m \ge 1$, any sequence of $R \le \lceil\log_2(2+m)\rceil$ adaptive requests $B_1,\ldots,B_R \subseteq Y$ (where each $B_r$ may depend on all earlier replies) can be answered in order deterministically using
\[
  O\bigl(m + e_G(X)\bigr)
\]
rank queries on $M$ and $O\bigl(n(m + e_G(X)) + m^2\log^2(2+m)\bigr)$ computation time. Here the implied constants are absolute (independent of $M$, $n$, $|D|$, $|Y|$, and $m$).
\end{lemma}

\begin{proof}
If $R = 0$ there is nothing to do ($0$ queries, $O(1)$ time); assume $R \ge 1$. Let $p$ be the largest power of two with $p \le m^{1/12}$. If $p = 1$ (i.e., $m < 2^{12} = 4096$), then $R \le \lceil\log_2 4097\rceil = 13$, so answering every request by direct singleton queries $f_B(\{x\})$ ($x \in X$) uses at most $13m$ rank queries and $O(nm)$ time. Assume henceforth that $p \ge 2$ (so $m \ge 4096$ and $\frac{1}{2} m^{1/12} < p \le m^{1/12}$).

Maintain an undirected \emph{forbidden-pair graph} $H_{\mathrm{forb}}$ on vertex set $X$, initially edgeless, persisted across all $R$ requests. To answer a request $B \subseteq Y$, initialize the collection of certified additive blocks of size $1$ to $\{\{x\} : x \in X\}$, and grow certified additive blocks through sizes $b = 1, 2, 4, \ldots, p/2$ as follows.

At block size $b$, run up to $p$ passes on the currently available blocks of size $b$, maintaining a pool of newly formed certified blocks of size $2b$ (initially empty):
\begin{itemize}
  \item In one pass, scan the waiting blocks of size $b$ greedily to assemble full batches of $p$ blocks such that no two rows in \emph{distinct} blocks of the batch are adjacent in $H_{\mathrm{forb}}$.
  \item Whenever a full batch $\mathcal{B}$ of $p$ blocks is formed, add every unordered pair of rows belonging to \emph{distinct} blocks of $\mathcal{B}$ as an edge of $H_{\mathrm{forb}}$ (each such pair is new by the greedy rule, so adjacency lists remain duplicate-free), and process $\mathcal{B}$ by recursive bisection:
  \begin{enumerate}
    \item If the current list $\mathcal{L}$ has $k=1$ block, return that block as \emph{unmatched} to the next pass at size $b$.
    \item If $k \ge 2$ (always a power of two), split $\mathcal{L}$ into halves $\mathcal{L}_1, \mathcal{L}_2$ of $k/2$ blocks each, set $U := \bigcup \mathcal{L}_1$ and $V := \bigcup \mathcal{L}_2$, and run the cut-additivity test~\eqref{eq:crossrank} on $(U,V)$ (three rank queries). On success, pair the blocks of $\mathcal{L}_1$ and $\mathcal{L}_2$ in bijection; by Lemma~\ref{lem:cuttest}(ii) each merged pair is a certified additive block of size $2b$, placed in the size-$2b$ pool. On failure, recurse on $\mathcal{L}_1$ and $\mathcal{L}_2$ separately.
  \end{enumerate}
  \item If the greedy scan stalls before collecting $p$ mutually non-forbidden blocks, terminate the pass immediately: answer \emph{every} row in the incomplete batch and in all remaining waiting blocks of that pass by direct singleton queries $f_B(\{x\})$, and discard those blocks.
\end{itemize}
After all $p$ passes at size $b$, answer every row in any still-unmatched blocks of size $b$ by direct singleton queries and discard them; then advance to size $2b$ with the size-$2b$ pool. After size $p/2$ finishes, read each completed certified additive block of size $p$ using Lemma~\ref{lem:bshouty}. Correctness is immediate from Lemma~\ref{lem:cuttest} and Lemma~\ref{lem:bshouty}.

\medskip\noindent\textit{Distinct edge witnesses.}
By Lemma~\ref{lem:cuttest}(ii), each failed cut test $(U,V)$ is witnessed by at least one edge $uv \in E(G[X])$ with $u \in U$ and $v \in V$. We claim that no edge $uv \in E(G[X])$ can witness two failed cut tests across the entire sequence of $R$ requests:
\begin{itemize}
  \item Within a single full batch $\mathcal{B}$, $u$ and $v$ lie in distinct blocks $B_u \ne B_v$ of $\mathcal{B}$, and $(u,v)$ crosses a tested cut $(U,V)$ only at the unique lowest common ancestor of leaves $B_u$ and $B_v$ in the binary recursion tree of $\mathcal{B}$.
  \item Across two distinct full batches $\mathcal{B}_1$ (earlier) and $\mathcal{B}_2$ (later), if $\{u,v\}$ crosses a tested cut in $\mathcal{B}_1$, then $u$ and $v$ lie in distinct blocks of $\mathcal{B}_1$ and hence $\{u,v\}$ is added to $H_{\mathrm{forb}}$ when $\mathcal{B}_1$ is formed; thus $u$ and $v$ cannot lie in distinct blocks of $\mathcal{B}_2$, and if they lie in the same block of $\mathcal{B}_2$, that block is never split by a cut test in $\mathcal{B}_2$.
\end{itemize}
Hence the total number $F$ of failed cut tests over all $R$ requests satisfies $F \le e_G(X)$.

\medskip\noindent\textit{Query accounting.}
We bound the four sources of rank queries over the $R \le \lceil\log_2(2+m)\rceil$ requests:
\begin{enumerate}
  \item \emph{Cut tests in full batches.} The recursion tree of a batch with $f$ failures is a full binary tree with $f$ internal nodes (failed tests) and $f+1$ leaves (each a succeeding test or an unmatched $k=1$ block). Thus it performs at most $2f+1$ cut tests and yields at most $f+1$ unmatched blocks.
  If $f \ge 1$, this is at most $3f$ cut tests ($\le 9f$ queries) and at most $2f$ unmatched blocks; summing over all failing batches gives at most $9F \le 9 e_G(X)$ queries.
  If $f = 0$ (a \emph{failure-free} batch), it performs $1$ cut test ($3$ queries), yields $0$ unmatched blocks, and moves $bp$ rows permanently from size $b$ to size $2b$. Hence at most $m/(bp)$ failure-free batches occur at size $b$ in one request, summing over $b \in \{1,2,\ldots,p/2\}$ to fewer than $2m/p$ batches ($< 6m/p$ queries) per request. Across all $R$ requests this costs at most $6m R/p = O(m)$, since $p > \frac{1}{2}m^{1/12}$ and $R = O(\log m)$.
  \item \emph{Blocks unmatched after $p$ passes.} Each block of size $b \le p/2$ surviving all $p$ passes at size $b$ in request $r$ was returned unmatched in all $p$ passes. If $u(r,b)$ counts unmatched-block events at size $b$ in request $r$, at most $u(r,b)/p$ blocks survive, costing at most $b \cdot u(r,b)/p \le \frac{1}{2} u(r,b)$ singleton queries. Summing over all $r$ and $b$ gives at most $\frac{1}{2} \cdot 2F = F \le e_G(X)$ queries.
  \item \emph{Stalled passes.} In each request, size, and pass, a row belongs to at most one full batch, and each full batch has $bp \le p^2/2$ rows. Hence at all times every row $x \in X$ has $\deg_{H_{\mathrm{forb}}}(x) \le \frac{1}{2} p^3 (\log_2 p) R$. A chosen block $B_0$ of size $b \le p/2$ therefore conflicts with at most $\sum_{x \in B_0} \deg_{H_{\mathrm{forb}}}(x) \le \frac{1}{4} p^4 (\log_2 p) R$ pairwise-disjoint waiting blocks. At a stall, fewer than $p$ blocks have been chosen and every waiting block conflicts with one of them, leaving at most $(p-1)\bigl(1 + \frac{1}{4} p^4 (\log_2 p) R\bigr) \le \frac{1}{2} p^5 (\log_2 p) R$ blocks (since $p \ge 2, \log_2 p \ge 1, R \ge 1$), hence at most $\frac{1}{4} p^6 (\log_2 p) R$ rows per stall. Across $R$ requests, $\log_2 p$ sizes, and $p$ passes per size, stalled passes use at most
  \[
    \frac{1}{4} p^7 (\log_2 p)^2 R^2 \;\le\; \frac{1}{4} m^{7/12} \lceil\log_2(2+m)\rceil^4 \;=\; O(m)
  \]
  singleton queries.
  \item \emph{Coin weighing on completed size-$p$ blocks.} Each request produces at most $m/p$ disjoint completed blocks of size $p$. By Lemma~\ref{lem:bshouty}, reading them costs at most $\frac{m}{p} \cdot \frac{12p}{\log_2(2+p)} = \frac{12m}{\log_2(2+p)}$ queries per request. Since $m \ge 4096$ and $2p > m^{1/12}$ with $\log_2(2+p) \ge 2$, we have $\log_2(2+m) < \log_2(2m) < 12(\log_2 p + 1) + 1 = 12\log_2 p + 13 < 19\log_2(2+p)$ and hence $R \le \lceil\log_2(2+m)\rceil < 20\log_2(2+p)$. Across all $R$ requests, coin weighing uses fewer than $240m$ queries.
\end{enumerate}
Summing~(i)--(iv) yields $O(m + e_G(X))$ rank queries with an absolute constant.

\medskip\noindent\textit{Deterministic computation time.}
Preparing the arguments of the $O(m + e_G(X))$ rank queries on $M$ takes $O(n(m + e_G(X)))$ time. Re-indexing $X$ and initializing adjacency lists for $H_{\mathrm{forb}}$ take $O(m)$ time. In each pass at size $b$, forming one batch takes $O(m)$ time using a boolean array of length $m$ to mark forbidden neighbors of chosen blocks (at most $p \cdot b \cdot \frac{1}{2}p^3(\log_2 p)R = O(p^5\log^2 m) = O(m)$ neighbor markings per batch, plus scanning at most $m$ rows in waiting blocks). Since each pass forms at most $m/(bp) + 1 \le m/p + 1$ batches, greedy batching and recursive-bisection block merging take $O(m^2/p + m)$ time per pass, and adding all cross-block pairs of full batches to $H_{\mathrm{forb}}$ takes $O((m/(bp))(bp)^2) = O(mp^2)$ time per pass. Summing over $p$ passes, $\log_2 p$ sizes, and $R$ requests takes $O(R(\log_2 p)(m^2 + mp^3)) = O(m^2\log^2(2+m))$ time (as $p^3 \le m^{1/4} < m$). Finally, Bshouty decoding on at most $m/p$ blocks per request takes $O(R \cdot (m/p) \cdot p^2/\log_2(2+p)) = O(mp) = O(m^2)$ time. Combining all terms yields $O(n(m+e_G(X)) + m^2\log^2(2+m))$.
\end{proof}

\subsection{Deterministic support learning for globally additive matroids}
When every nonbasis element has support size at most $1$ (i.e., a simple partition matroid possibly with loops and coloops), $G$ is edgeless and every request function $f_B$ is globally additive on the basis. In this regime, combining Lemma~\ref{lem:bshouty} directly with dyadic binning via the method of conditional expectations recovers all supports deterministically in $O(n_0)$ rank queries without needing to strip loops in advance.

\begin{lemma}[Additive support learning]\label{lem:additive}
Let $N$ be a matroid on $n_0$ elements with a known basis $D_0$ and nonbasis $Y_0 = E(N) \setm D_0$ such that $|S_y^N| \le 1$ for every $y \in Y_0$. Then all supports $\{S_y^N : y \in Y_0\}$ can be recovered deterministically using $O(n_0)$ rank queries on $N$ and $\poly(n_0)$ computation time.
\end{lemma}

\begin{proof}
Set $N_0 := |Y_0|$. If $N_0 = 0$ or $|D_0| = 0$, every $y \in Y_0$ has $S_y^N = \varnothing$ ($0$ queries); assume $N_0 \ge 1$ and $|D_0| \ge 1$. Because $|S_y^N| \le 1$ for all $y \in Y_0$, the row-clique graph $G_N$ on $D_0$ is edgeless, so repeated application of Lemma~\ref{lem:cuttest}(ii) shows that for every $B \subseteq Y_0$, $D_0$ is a certified additive block for $f_B^N$:
\[
  f_B^N(A) = \sum_{x \in A} \ind_{\{B \cap N_x \ne \varnothing\}} \qquad (A \subseteq D_0),
\]
where $N_x := \{y \in Y_0 : x \in S_y^N\}$ and $\delta_x := |N_x|$. Notice that the sets $N_x$ ($x \in D_0$) are pairwise disjoint subsets of $Y_0$, so $\sum_{x \in D_0} \delta_x \le N_0$.

Maintain a set $U \subseteq D_0$ of unfinished rows (initially $U = D_0$) and proceed in scales $a = 1, 2, 4, \ldots$ (powers of two) until $U = \varnothing$. Let $m_a := |U| \ge 1$ at the start of scale $a$ (and set $m_a := 0$ for all scales $a$ after termination). Initialize candidate sets $C_x := Y_0$ for all $x \in U$, and \emph{freeze} any $x \in U$ with $|C_x| \le 64a$.

If $64a < N_0$, execute $R_a := 2\lceil\log_2(2N_0/a)\rceil$ rounds. In each round, let $U_{\mathrm{act}} \subseteq U$ be the currently unfrozen rows; if $U_{\mathrm{act}} = \varnothing$, stop the rounds. Write $s_x := |C_x| > 64a$ for $x \in U_{\mathrm{act}}$. We deterministically partition $Y_0$ into $8a$ bins $Q_1,\ldots,Q_{8a}$ (allowing empty bins) satisfying
\begin{equation}\label{eq:potential}
  \Phi(Q_1,\ldots,Q_{8a})
  \;:=\; \sum_{x \in U_{\mathrm{act}}} \frac{1}{s_x} \sum_{i=1}^{8a} \left(|C_x \cap Q_i| - \frac{s_x}{8a}\right)^2
  \;\le\; m_a.
\end{equation}
To construct $(Q_1,\ldots,Q_{8a})$, observe that assigning each $y \in Y_0$ independently and uniformly to one of the $8a$ bins gives $|C_x \cap Q_i| \sim \operatorname{Bin}(s_x, \frac{1}{8a})$ with variance $s_x \frac{1}{8a}(1 - \frac{1}{8a})$, so $\E[\Phi] = |U_{\mathrm{act}}|(1 - \frac{1}{8a}) \le m_a$. Expanding the square gives
\[
  \Phi = \sum_{x \in U_{\mathrm{act}}} \frac{1}{s_x}\left(s_x - \frac{s_x^2}{8a} + 2\sum_{\{y,y'\} \subseteq C_x} \ind_{\{\mathrm{bin}(y)=\mathrm{bin}(y')\}}\right).
\]
Placing columns $y_1,\ldots,y_{N_0}$ sequentially by the method of conditional expectations, any pair involving a strictly later unplaced column has collision probability $1/(8a)$ regardless of the bin chosen for $y_t$. Hence minimizing the conditional expectation of $\Phi$ at step $t$ reduces to choosing $i \in [8a]$ minimizing
\[
  \sum_{\substack{x \in U_{\mathrm{act}} \\ y_t \in C_x}} \frac{|C_x \cap Q_i^{(<t)}|}{s_x},
\]
where $Q_i^{(<t)}$ denotes the elements already placed in bin $i$. Multiplying by the common denominator $\prod_{x \in U_{\mathrm{act}}} s_x \le n_0^{n_0}$ (of bit-length at most $n_0\log_2 n_0$) makes every step exact integer arithmetic in $\poly(n_0)$ deterministic time, and guarantees~\eqref{eq:potential}.

Next, answer the $8a$ requests $Q_1,\ldots,Q_{8a}$ on $U_{\mathrm{act}}$ using Lemma~\ref{lem:bshouty} (each costing at most $12 m_a / \log_2(2+m_a)$ queries, since $m \mapsto m/\log_2(2+m)$ is increasing for $m \ge 1$). For each $x \in U_{\mathrm{act}}$, replace $C_x$ by $C_x \cap \bigcup_{i : f_{Q_i}^N(\{x\}) = 1} Q_i$, and freeze $x$ if $|C_x| \le 64a$. Since $N_x \cap Q_i \ne \varnothing \implies f_{Q_i}^N(\{x\}) = 1$, the invariant $N_x \subseteq C_x$ is preserved throughout.

After the rounds (or immediately if $64a \ge N_0$), for every frozen row $x$ test each $y \in C_x$ with one singleton query $f_{\{y\}}^N(\{x\})$ (at most $64a$ queries per frozen row) to determine $N_x$ exactly. Remove all frozen rows from $U$, double $a \leftarrow 2a$, and continue. Because $64a \ge N_0$ freezes every remaining row, the procedure terminates in $O(\log(n_0+2))$ scales with exact supports $S_y^N = \{x \in D_0 : y \in N_x\}$.

\medskip\noindent\textit{Query and time bounds.}
In any round at scale $a$ (with $64a < N_0$), call $x \in U_{\mathrm{act}}$ \emph{good} if its summand in~\eqref{eq:potential} is at most $8$, and \emph{bad} otherwise. By~\eqref{eq:potential}, at most $m_a/8$ rows are bad in each round. For a good row $x$ and any index set $I \subseteq [8a]$ with $|I| \le a$, Cauchy--Schwarz and $s_x > 64a$ give
\[
  \sum_{i \in I} |C_x \cap Q_i|
  \;\le\; \frac{|I|s_x}{8a} + \sqrt{|I| \sum_{i \in I} \left(|C_x \cap Q_i| - \frac{s_x}{8a}\right)^2}
  \;\le\; \frac{s_x}{8} + \sqrt{8a s_x}
  \;<\; \left(\frac{1}{8} + \frac{1}{2\sqrt{2}}\right) s_x
  \;<\; \frac{s_x}{2}.
\]
If $\delta_x \le a$, at most $a$ bins return $1$ at $x$, so each good round strictly more than halves $|C_x|$. After $\lceil\log_2(2N_0/a)\rceil = R_a/2$ good rounds, $|C_x| \le N_0 / (2N_0/a) = a/2 < 64a$, so $x$ must freeze. Hence any row with $\delta_x \le a$ that remains unfrozen after all $R_a$ rounds was bad in strictly more than $R_a/2$ rounds. Double-counting bad (row, round) pairs bounds the number of such rows by $(R_a \cdot m_a/8) / (R_a/2) = m_a/4$. Adding rows with $\delta_x > a$ (and noting $m_{2a}=0$ when $64a \ge N_0$) gives, for every power of two $a \ge 1$,
\[
  m_{2a} \;\le\; \frac{m_a}{4} + \bigl|\{x \in D_0 : \delta_x > a\}\bigr|.
\]
Multiplying by $2a$ and summing over all powers of two $a \ge 1$ yields
\[
  \sum_{a \ge 1} a m_a - m_1
  \;=\; \sum_{a \ge 1} 2a m_{2a}
  \;\le\; \frac{1}{2} \sum_{a \ge 1} a m_a + 2 \sum_{x \in D_0} \sum_{\substack{a = 2^\ell \\ 1 \le a < \delta_x}} a
  \;\le\; \frac{1}{2}\sum_{a \ge 1} a m_a + 4\sum_{x \in D_0} \delta_x,
\]
and therefore $\sum_{a \ge 1} a m_a \le 2|D_0| + 8\sum_{x \in D_0}\delta_x \le 2|D_0| + 8N_0 \le 8n_0$.

Individual checks of frozen rows cost at most $64\sum_a a m_a = O(n_0)$ queries. For scales with $64a < N_0$, we have $2N_0/a > 128$, so $R_a \le 4\log_2(2N_0/a)$ and the bin requests at scale $a$ cost at most $384\, a m_a \frac{\log_2(2N_0/a)}{\log_2(2+m_a)}$ queries (with $0$ queries if $m_a = 0$).
\begin{itemize}
  \item If $m_a \ge \sqrt{N_0/a}$, then $\log_2(2+m_a) > \frac{1}{2}\log_2(N_0/a)$ while $\log_2(2N_0/a) < \frac{7}{6}\log_2(N_0/a)$ (since $N_0/a > 64$), so the bin requests cost $O(a m_a)$, summing to $O(n_0)$ over all such scales.
  \item If $m_a < \sqrt{N_0/a}$, then $\log_2(2+m_a) \ge 1$, so the bin requests cost at most $384\sqrt{N_0 a}\log_2(2N_0/a)$. Letting $a_{\max}$ be the largest power of two with $64 a_{\max} < N_0$ (so $N_0/128 \le a_{\max} < N_0/64$) and writing $a = a_{\max} 2^{-s}$ ($s \ge 0$), we get $\sqrt{N_0 a} < \frac{N_0}{8} 2^{-s/2}$ and $\log_2(2N_0/a) \le s + 8$. Summing over $s \ge 0$ yields at most $48 N_0 \sum_{s=0}^\infty (s+8) 2^{-s/2} = O(N_0)$ queries.
\end{itemize}
Thus the total query count is $O(n_0)$. There are $O(\log(n_0+2))$ scales, each running $O(\log(n_0+2))$ rounds with $8a < N_0/8 \le n_0$ bins, exact integer arithmetic of bit-length $O(n_0\log(n_0+2))$, and at most $\sum_{64a < N_0} 8a R_a \le \frac{N_0}{4}\sum_{s=0}^\infty (s+8)2^{-s} = \frac{9}{2}N_0 = O(n_0)$ calls to Lemma~\ref{lem:bshouty}, so the total deterministic computation time is $\poly(n_0)$.
\end{proof}

\begin{remark}[Alternative via Chakrabarty--Liao~\cite{CL2024}]\label{rem:cl-loops}
In Phase~2 of Algorithm~\ref{alg:main} (Section~\ref{sec:main}), one may alternatively replace Lemma~\ref{lem:additive} with Chakrabarty and Liao's deterministic $O(n)$ algorithm for simple partitions~\cite[Theorem~1]{CL2024}. Because~\cite[Theorem~1]{CL2024} assumes a \emph{loop-free} partition, invoking it on the Step~4 matroids $M_1$ (a minor of $M$) and $M_2$ (a minor of the dual $M^*$) requires first removing the loops $E_0 = \{y \in Y : r(\{y\}) = 0\}$ of $M_1$ and $E_1 = \{x \in D : r(E\setm\{x\}) = |D|-1\}$ of $M_2$ (coloops of $M$) in $n$ rank queries. Lemma~\ref{lem:additive} handles loops natively without preprocessing and keeps the proof self-contained.
\end{remark}

\section{Learning Arbitrary Partition Matroids}\label{sec:main}

\subsection{Algorithm specification}
Fix an arbitrary deterministic linear order $\prec$ on $E$ (for instance, identifying $E = \{1,\ldots,n\}$) used for all tie-breaking. Algorithm~\ref{alg:main} (page~\pageref{alg:main}) recovers the canonical decomposition of an arbitrary partition matroid $M$ on $E$ in three phases. Whenever the algorithm samples an element independently with dyadic probability $p = 2^{-(j+1)}$, it draws $j+1$ independent fair random bits and includes the element if and only if all $j+1$ bits equal $1$.

\begin{figure}[!tp]
\begin{minipage}{\textwidth}
\refstepcounter{alg}\label{alg:main}%
\hrule
\vspace{4pt}
\noindent\textbf{Algorithm~\thealg} (\textsc{LearnPartitionMatroid}).
\textit{Input:} Ground set $E$ of size $n \ge 0$ (ordered by $\prec$); rank oracle $r : 2^E \to \{0,\ldots,n\}$ for a partition matroid $M$.
\textit{Output:} Canonical decomposition $(E_0, E_1, \{(P_i,r_i)\}_{i=1}^k)$.\par
\vspace{3pt}
\hrule
\vspace{4pt}
\small
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2em,itemsep=2pt]
  \item \textbf{Empty base case.} If $n = 0$, return $(\varnothing, \varnothing, \varnothing)$.

  \item \textbf{Phase 0 (Deterministic balanced-minor reduction).}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=1pt]
    \item Greedily build a basis $D$ of $M$: set $D \leftarrow \varnothing$; for each $e \in E$ in $\prec$-order, if $r(D \cup \{e\}) > |D|$ then $D \leftarrow D \cup \{e\}$. Set $Y \leftarrow E \setm D$.
    \item Greedily build a basis $I_2$ of $M\res Y$: set $I_2 \leftarrow \varnothing$; for each $y \in Y$ in $\prec$-order, if $r(I_2 \cup \{y\}) > |I_2|$ then $I_2 \leftarrow I_2 \cup \{y\}$.
    \item Greedily build a basis $I_1$ of $M^*\res D$: set $I_1 \leftarrow \varnothing$; for each $x \in D$ in $\prec$-order, if $r(E \setm (I_1 \cup \{x\})) = |D|$ then $I_1 \leftarrow I_1 \cup \{x\}$.
    \item Set $m \leftarrow |I_1|$ (note $|I_1| = |I_2|$). If $m = 0$, return $(Y, D, \varnothing)$.
  \end{enumerate}

  \item \textbf{Phase 1 (Multiscale transversal extraction).}
  Initialize $U_1 \leftarrow I_1$, $U_2 \leftarrow I_2$, and empty ordered lists $T_1^{\mathrm{all}} \leftarrow ()$, $T_2^{\mathrm{all}} \leftarrow ()$.
  While $m' := |U_1| > 0$, run a \emph{pass}:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=1pt]
    \item Initialize pass-local matched lists $T_1 \leftarrow ()$, $T_2 \leftarrow ()$.
    \item For $j = \lfloor \log_2 m' \rfloor, \lfloor \log_2 m' \rfloor - 1, \ldots, 1, 0$, set $b \leftarrow 2^j$, $p \leftarrow 2^{-(j+1)}$, and repeat $\rho_b := 38(j+2)$ times:
    \begin{enumerate}[label=\textup{\arabic*.},leftmargin=1.6em,itemsep=1pt]
      \item \emph{Subsample:} Independently include each $x \in U_1$ into $S_1$ and each $y \in U_2$ into $S_2$ with exact dyadic probability $p = 2^{-(j+1)}$.
      \item \emph{Filter:} Relative to the current pass-local $(T_1,T_2)$, for each $x \in S_1$ compute $\phi_1(x;T_2) := r((D \setm \{x\}) \cup T_2) - (|D|-1)$, and for each $y \in S_2$ compute $\phi_2(y;T_1) := r((D \setm T_1) \cup \{y\}) - |D \setm T_1|$. Set $S_1' \leftarrow \{x \in S_1 : \phi_1(x;T_2) = 0\}$ and $S_2' \leftarrow \{y \in S_2 : \phi_2(y;T_1) = 0\}$.
      \item \emph{Parallel degree-1 search:} If $S_1' = \varnothing$ or $S_2' = \varnothing$, continue to the next round. Otherwise work in the implicit sub-minor $N' = (M/(D\setm S_1'))\res(S_1' \cup S_2')$ with $f_B^{N'}(A) = r((D \setm A) \cup B) - |D \setm A|$:
      \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
        \item If $|S_2'| = 1$, say $S_2' = \{y_0\}$: query $f_{\{y_0\}}^{N'}(\{x\})$ for each $x \in S_1'$. If $\{x \in S_1' : f_{\{y_0\}}^{N'}(\{x\})=1\}$ is nonempty, append its $\prec$-smallest element $x^*$ to $T_1$ and $y_0$ to $T_2$.
        \item If $|S_2'| \ge 2$: index $S_2'$ in $\prec$-order via $\idx : S_2' \to \{0,\ldots,|S_2'|-1\}$ using $L := \lceil\log_2|S_2'|\rceil$ bits (where $\bit_t(\cdot) \in \{0,1\}$ is the coefficient of $2^{t-1}$ in binary), and form the $2L$ requests $B_t := \{y \in S_2' : \bit_t(\idx(y))=1\}$ and $\overline{B}_t := S_2' \setm B_t$ ($1 \le t \le L$).
        \begin{itemize}[leftmargin=1.2em,itemsep=0pt]
          \item \emph{Case A ($|S_1'| < \sqrt{|S_2'|}$):} Answer all $2L$ requests on $S_1'$ by direct singleton queries.
          \item \emph{Case B ($|S_1'| \ge \sqrt{|S_2'|}$):} Partition the $2L$ requests into at most $4$ batches of length at most $\lceil\log_2(2+|S_1'|)\rceil$ and answer each batch on $X = S_1'$ in $N'$ via Lemma~\ref{lem:parallelread}.
        \end{itemize}
        Call $x \in S_1'$ \emph{passing} if $f_{B_t}^{N'}(\{x\}) + f_{\overline{B}_t}^{N'}(\{x\}) = 1$ for every $t \in [L]$. For each passing $x \in S_1'$, let $y_x \in S_2'$ be the element with binary index $(f_{B_1}^{N'}(\{x\}),\ldots,f_{B_L}^{N'}(\{x\}))$. For each distinct $y$ appearing as $y_x$ (in $\prec$-order), let $x^*(y)$ be the $\prec$-smallest passing $x$ with $y_x = y$, and append $(x^*(y), y)$ to $(T_1,T_2)$.
      \end{itemize}
    \end{enumerate}
    \item \emph{End-of-pass update:} Append $(T_1,T_2)$ to $(T_1^{\mathrm{all}}, T_2^{\mathrm{all}})$, update
    \[
      U_1 \leftarrow \{x \in U_1 : \phi_1(x;T_2) = 0\}, \qquad
      U_2 \leftarrow \{y \in U_2 : \phi_2(y;T_1) = 0\}
    \]
    using the final pass-local $(T_1,T_2)$, and proceed to the next pass.
  \end{enumerate}

  \item \textbf{Phase 2 (Deterministic simple-partition finishing).}
  Let $(t_1^{(1)},t_2^{(1)}),\ldots,(t_1^{(k)},t_2^{(k)})$ be the pairs in $(T_1^{\mathrm{all}},T_2^{\mathrm{all}})$.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=1pt]
    \item Run Lemma~\ref{lem:additive} on $M_1 := (M/(D\setm T_1^{\mathrm{all}}))\res(T_1^{\mathrm{all}}\cup Y)$ with basis $T_1^{\mathrm{all}}$ and rank $r_{M_1}(S) = r(S \cup (D \setm T_1^{\mathrm{all}})) - |D \setm T_1^{\mathrm{all}}|$ to recover $S_y^{M_1}$ for all $y \in Y$.
    \item Run Lemma~\ref{lem:additive} on $M_2 := (M\res(D \cup T_2^{\mathrm{all}}))^*$ with basis $T_2^{\mathrm{all}}$ and rank $r_{M_2}(S) = |S| + r((D \cup T_2^{\mathrm{all}})\setm S) - |D|$ to recover $S_x^{M_2}$ for all $x \in D$.
    \item Set $E_0 \leftarrow \{y \in Y : S_y^{M_1} = \varnothing\}$, $E_1 \leftarrow \{x \in D : S_x^{M_2} = \varnothing\}$, and for each $i \in [k]$ set $D_i \leftarrow \{x \in D : S_x^{M_2} = \{t_2^{(i)}\}\}$, $Y_i \leftarrow \{y \in Y : S_y^{M_1} = \{t_1^{(i)}\}\}$, $P_i \leftarrow D_i \cup Y_i$, and $r_i \leftarrow |D_i|$. Return $(E_0, E_1, \{(P_i,r_i)\}_{i=1}^k)$.
  \end{enumerate}
\end{enumerate}
\vspace{2pt}
\hrule
\end{minipage}
\end{figure}

\subsection{A worked example}\label{sec:example}
Before proving Theorem~\ref{thm:main}, we trace Algorithm~\ref{alg:main} on a small mixed-capacity instance with a loop and a coloop.

\begin{example}
Let $E = \{1,2,\ldots,10\}$ with standard order $<$ and
\[
  M \;=\; U_{0,1}(\{1\}) \oplus U_{1,1}(\{2\}) \oplus U_{2,4}(\{3,4,5,6\}) \oplus U_{1,4}(\{7,8,9,10\}),
\]
so $E_0=\{1\}$, $E_1=\{2\}$, $P_1=\{3,4,5,6\}$ ($r_1=2, r_1^*=2, b_1=2$), and $P_2=\{7,8,9,10\}$ ($r_2=1, r_2^*=3, b_2=1$).
\begin{itemize}
  \item \emph{Phase 0 ($20$ queries).} Scanning $1,\ldots,10$ greedily selects $D = \{2,3,4,7\}$ ($|D|=4$) and $Y = \{1,5,6,8,9,10\}$. A greedy basis of $M\res Y$ skips the loop $1$, takes $5,6,8$, and skips $9,10$, giving $I_2 = \{5,6,8\}$. A greedy basis of $M^*\res D$ tests $r(E\setm(I_1\cup\{x\}))=4$: it skips the coloop $2$ ($r(E\setm\{2\})=3$) and takes $I_1 = \{3,4,7\}$. Thus $m = |I_1| = |I_2| = 3$ and the balanced minor is $N = U_{2,4}(\{3,4,5,6\}) \oplus U_{1,2}(\{7,8\})$.
  \item \emph{Phase 1 (Pass 0).} Initially $U_1 = \{3,4,7\}$, $U_2 = \{5,6,8\}$, $T_1 = T_2 = ()$, and the pass sweeps $j=1$ ($b=2, p=1/4$) then $j=0$ ($b=1, p=1/2$).
  \begin{itemize}
    \item \emph{Collision rejection.} Suppose a round at $b=2$ draws $S_1 = \{3,7\}$ and $S_2 = \{5,6,8\}$ (all survive filtering since $T_1=T_2=()$); indexing $5 \mapsto (0,0)$, $6 \mapsto (1,0)$, $8 \mapsto (0,1)$ (writing $(\bit_1,\bit_2)$) gives $L=2$ with $B_1=\{6\}$, $\overline{B}_1=\{5,8\}$, $B_2=\{8\}$, $\overline{B}_2=\{5,6\}$. For $x=3 \in P_1$, both $5$ and $6$ lie in $S_2'\cap P_1$, so $f_{B_1}^{N'}(\{3\}) + f_{\overline{B}_1}^{N'}(\{3\}) = 1 + 1 = 2 \ne 1$, rejecting $x=3$ with zero false match; meanwhile $x=7 \in P_2$ has $S_2'\cap P_2 = \{8\}$, passing with $(f_{B_1}^{N'}(\{7\}), f_{B_2}^{N'}(\{7\})) = (0,1) \mapsto 8$ and appending $(7,8)$ to $(T_1,T_2)$.
    \item \emph{Discovery with tie-breaking and a loop in $N'$.} Suppose instead that $T_1=T_2=()$ and a round at $b=2$ draws $S_1 = \{3,4\}$ and $S_2 = \{5,8\}$, so $S_1'=\{3,4\}$ and $S_2'=\{5,8\}$ ($8$ is a loop in $N'$). Indexing $5 \mapsto 0, 8 \mapsto 1$ gives $B_1 = \{8\}, \overline{B}_1 = \{5\}$. For both $x \in \{3,4\}$, $f_{\{8\}}^{N'}(\{x\}) = r((D\setm\{x\})\cup\{8\})-3 = 0$ and $f_{\{5\}}^{N'}(\{x\}) = r((D\setm\{x\})\cup\{5\})-3 = 1$, so both decode to $y=5$. Deterministic tie-breaking selects the smallest partner $x^*=3$, setting $T_1=(3), T_2=(5)$.
    \item \emph{Single-query filtering at the next scale.} Continuing from the second scenario with $T_1=(3), T_2=(5)$ (and abbreviating $\phi_1(x) := \phi_1(x;T_2)$, $\phi_2(y) := \phi_2(y;T_1)$), suppose a later round at $b=1$ draws $S_1=\{4,7\}$ and $S_2=\{6,8\}$. Filtering computes $\phi_1(4) = r(\{2,3,5,7\})-3 = 1$ (discarded), $\phi_1(7) = r(\{2,3,4,5\})-3 = 0$ (kept), $\phi_2(6) = r(\{2,4,6,7\})-3 = 1$ (discarded), and $\phi_2(8) = r(\{2,4,7,8\})-3 = 0$ (kept). Hence $S_1'=\{7\}$ and $S_2'=\{8\}$; the $|S_2'|=1$ branch tests $f_{\{8\}}^{N'}(\{7\}) = r(\{2,3,4,8\})-3 = 1$ and appends $(7,8)$ to $(T_1,T_2)$.
  \end{itemize}
  End-of-pass filtering removes all elements of $U_1, U_2$, terminating Phase~1 with matched pairs $(3,5)$ and $(7,8)$.
  \item \emph{Phase 2.} Lemma~\ref{lem:additive} on $M_1 = U_{0,1}(\{1\}) \oplus U_{1,3}(\{3,5,6\}) \oplus U_{1,4}(\{7,8,9,10\})$ recovers $E_0=\{1\}$, $Y_1=\{5,6\}$, $Y_2=\{8,9,10\}$; Lemma~\ref{lem:additive} on $M_2 = U_{0,1}(\{2\}) \oplus U_{1,3}(\{5,3,4\}) \oplus U_{1,2}(\{8,7\})$ recovers $E_1=\{2\}$, $D_1=\{3,4\}$, $D_2=\{7\}$. Recombining via $(3,5)$ and $(7,8)$ outputs $E_0=\{1\}$, $E_1=\{2\}$, $(\{3,4,5,6\},2)$, and $(\{7,8,9,10\},1)$.
\end{itemize}
\end{example}

\subsection{Proof of Theorem~\ref{thm:main}}
Fix an arbitrary partition matroid $M$ on $E$ with canonical decomposition~\eqref{eq:canonical}, and set $r_i^* := |P_i| - r_i \ge 1$ and $b_i := \min\{r_i, r_i^*\} \ge 1$ for $i \in [k]$. If $n = 0$, Step~1 returns $(\varnothing,\varnothing,\varnothing)$ with $0$ queries, $\tau := 0$ passes, and $O(1)$ time. Assume $n \ge 1$.

\medskip\noindent\textbf{Phase 0 (Balanced-minor reduction).}
Step~2(a) finds a basis $D$ of $M$ in $n$ rank queries. By direct-sum additivity of~\eqref{eq:canonical}, $E_0 \subseteq Y = E \setm D$, $E_1 \subseteq D$, $|D \cap P_i| = r_i$, and $|Y \cap P_i| = r_i^*$ for every $i \in [k]$.
In Step~2(b), $M\res Y = U_{0,|E_0|} \oplus \bigoplus_{i=1}^k U_{b_i, r_i^*}$, so the greedy basis $I_2$ of $M\res Y$ ($|Y|$ queries) satisfies $I_2 \cap E_0 = \varnothing$ and $|I_2 \cap P_i| = b_i$ for all $i \in [k]$.
In Step~2(c), a subset $S \subseteq E$ is independent in $M^*$ if and only if $r_{M^*}(S) = |S|$, equivalently $r(E \setm S) = |D|$. Since $M^* = U_{|E_0|,|E_0|} \oplus U_{0,|E_1|} \oplus \bigoplus_{i=1}^k U_{r_i^*,|P_i|}$, we have $M^*\res D = U_{0,|E_1|} \oplus \bigoplus_{i=1}^k U_{b_i, r_i}$. Hence the greedy basis $I_1$ of $M^*\res D$ ($|D|$ queries) satisfies $I_1 \cap E_1 = \varnothing$ and $|I_1 \cap P_i| = b_i$ for all $i \in [k]$.
Thus Phase~0 uses exactly $n + |Y| + |D| = 2n$ deterministic queries and $O(n^2)$ deterministic time, producing
\[
  m := |I_1| = |I_2| = \sum_{i=1}^k b_i \;\le\; \frac{1}{2}\sum_{i=1}^k (r_i + r_i^*) \;\le\; \frac{n}{2}.
\]
Because $b_i \ge 1$ for every $i \in [k]$, we have $m = 0$ if and only if $k = 0$, in which case $E_0 = Y$ and $E_1 = D$, so Step~2(d) halts with the exact canonical decomposition (and $\tau := 0$, satisfying $\Prob[\tau > t] = 0 \le m/16^t$). Assume henceforth that $m \ge 1$ (hence $k \ge 1$).

\medskip\noindent\textbf{Phase 1: Zero-error correctness.}
For each $e \in I_1 \cup I_2$, let $i(e) \in [k]$ denote the unique part index with $e \in P_{i(e)}$. We maintain the \emph{Pass Invariant} at the start of each pass $t \ge 0$: there is a subset $\mathcal{R}_t \subseteq [k]$ of undiscovered part indices such that
\[
  U_1 = \bigsqcup_{i \in \mathcal{R}_t} (I_1 \cap P_i), \qquad
  U_2 = \bigsqcup_{i \in \mathcal{R}_t} (I_2 \cap P_i)
\]
(so $|U_1| = |U_2| = m_t := \sum_{i \in \mathcal{R}_t} b_i$), and $(T_1^{\mathrm{all}}, T_2^{\mathrm{all}})$ contains exactly one matched pair $(t_1^{(i)}, t_2^{(i)}) \in (I_1 \cap P_i) \times (I_2 \cap P_i)$ for each $i \in [k] \setm \mathcal{R}_t$. This holds at $t = 0$ with $\mathcal{R}_0 = [k]$.

Fix a pass with $m' = m_t > 0$ and $\mathcal{R} = \mathcal{R}_t$. We maintain the \emph{Round Invariant}: prior to round $s$, there is a subset $\mathcal{F} \subseteq \mathcal{R}$ such that $(T_1,T_2)$ contains exactly one matched pair in $(U_1 \cap P_i) \times (U_2 \cap P_i)$ for each $i \in \mathcal{F}$, and $(\mathcal{F}, T_1, T_2)$ is a deterministic function of $(U_1,U_2)$ and the subsampling outcomes $(S_1,S_2)$ of strictly earlier rounds in the pass. This holds initially with $\mathcal{F} = \varnothing$.

In Step~3(b)2, writing $\phi_1(x) := \phi_1(x;T_2)$ and $\phi_2(y) := \phi_2(y;T_1)$ for the current pass-local $(T_1,T_2)$, consider any $x \in U_1$ and $y \in U_2$. Because $x \in D \setm E_1$ and $T_2 \subseteq U_2 \subseteq Y \setm E_0$ satisfies $|T_2 \cap P_i| = \ind_{\{i \in \mathcal{F}\}}$, the set $(D \setm \{x\}) \cup T_2$ contains all of $E_1$, at least $r_i$ elements in every $P_i$ with $i \ne i(x)$, and $(r_{i(x)} - 1) + \ind_{\{i(x) \in \mathcal{F}\}} \le r_{i(x)}$ elements in $P_{i(x)}$. Hence
\[
  \phi_1(x) = r\bigl((D \setm \{x\}) \cup T_2\bigr) - (|D|-1) = \ind_{\{i(x) \in \mathcal{F}\}}.
\]
Symmetrically, $D \setm T_1$ contains all of $E_1$ and $r_i - \ind_{\{i \in \mathcal{F}\}}$ elements of each $P_i$, while $y \in P_{i(y)} \setm D$, so adding $y$ increases the rank by $1$ if and only if $i(y) \in \mathcal{F}$:
\[
  \phi_2(y) = r\bigl((D \setm T_1) \cup \{y\}\bigr) - |D \setm T_1| = \ind_{\{i(y) \in \mathcal{F}\}}.
\]
(Note that evaluating $\phi_1,\phi_2$ with the cumulative sets $T_1^{\mathrm{all}} \cup T_1, T_2^{\mathrm{all}} \cup T_2$ would produce the identical indicators on $U_1, U_2$, since $T_1^{\mathrm{all}}, T_2^{\mathrm{all}}$ are disjoint from $\bigcup_{i \in \mathcal{R}} P_i$.)
Therefore $S_1' = S_1 \cap \bigcup_{i \in \mathcal{R} \setm \mathcal{F}} P_i$ and $S_2' = S_2 \cap \bigcup_{i \in \mathcal{R} \setm \mathcal{F}} P_i$.

If $S_1', S_2' \ne \varnothing$, put $c_i := |S_1' \cap P_i|, d_i := |S_2' \cap P_i|$ ($i \in \mathcal{R} \setm \mathcal{F}$). Contracting $D \setm S_1'$ removes $E_1$ and inactive basis rows, lowering active capacities to $c_i$; restriction discards remaining columns, so
\[
  N' := \bigl(M/(D \setm S_1')\bigr)\res(S_1' \cup S_2') \;=\; \bigoplus_{i \in \mathcal{R} \setm \mathcal{F}} U_{c_i,\, c_i + d_i}.
\]
Even if $c_i = 0 < d_i$ (which creates $d_i$ loops in $N'$ with empty supports), $S_1'$ is independent and spanning in $N'$, hence a basis of $N'$ with nonbasis $S_2'$. Its row-clique graph $G_{N'}$ on $S_1'$ is a subgraph of $\bigsqcup_{i \in \mathcal{R} \setm \mathcal{F}} K_{c_i}$, so
\begin{equation}\label{eq:edge-pointwise}
  e_{G_{N'}}(S_1') \;\le\; \sum_{i \in \mathcal{R} \setm \mathcal{F}} \binom{c_i}{2}
  \;=\; \sum_{i \in \mathcal{R}} \ind_{\{i \notin \mathcal{F}\}} \binom{|S_1 \cap P_i|}{2}.
\end{equation}
(We set $e_{G_{N'}}(S_1') := 0$ whenever $S_1' = \varnothing$ or $S_2' = \varnothing$, so~\eqref{eq:edge-pointwise} holds unconditionally.)
For any $A \subseteq S_1'$ and $B \subseteq S_2'$, $(S_1' \setm A) \cup (D \setm S_1') = D \setm A$, so the basis-deletion request function~\eqref{eq:coinrank} of $(N',S_1')$ costs one rank query on $M$:
\[
  f_B^{N'}(A) = r_{N'}\bigl((S_1' \setm A) \cup B\bigr) - |S_1' \setm A| = r\bigl((D \setm A) \cup B\bigr) - |D \setm A|,
\]
and by Lemma~\ref{lem:cuttest}(i) satisfies $f_B^{N'}(\{x\}) = \ind_{\{B \cap P_{i(x)} \ne \varnothing\}}$ for all $x \in S_1'$.

Now check exact degree-1 decoding in Step~3(b)3:
\begin{itemize}
  \item If $|S_2'| = 1$ ($S_2' = \{y_0\}$), then $f_{\{y_0\}}^{N'}(\{x\}) = 1$ iff $x \in S_1' \cap P_{i(y_0)}$, so appending $(x^*, y_0)$ whenever this set is nonempty discovers $i(y_0) \in \mathcal{R} \setm \mathcal{F}$ iff $|S_1 \cap P_{i(y_0)}| \ge 1$ and $|S_2 \cap P_{i(y_0)}| = 1$.
  \item If $|S_2'| \ge 2$, fix $x \in S_1'$ and let $D_x := S_2' \cap P_{i(x)}$. If $D_x = \varnothing$, then $f_{B_t}^{N'}(\{x\}) + f_{\overline{B}_t}^{N'}(\{x\}) = 0$ for every $t \in [L]$. If $|D_x| \ge 2$, two distinct elements of $D_x$ differ at some bit $t \in [L]$, giving $f_{B_t}^{N'}(\{x\}) + f_{\overline{B}_t}^{N'}(\{x\}) = 1 + 1 = 2$. If $D_x = \{y\}$, then $y$ lies in exactly one of $B_t, \overline{B}_t$ for every $t \in [L]$, so $f_{B_t}^{N'}(\{x\}) + f_{\overline{B}_t}^{N'}(\{x\}) = 1$ for all $t$ and $(f_{B_1}^{N'}(\{x\}),\ldots,f_{B_L}^{N'}(\{x\}))$ is the exact binary index of $y$. Thus $x \in S_1'$ passes if and only if $|S_2' \cap P_{i(x)}| = 1$, in which case $y_x$ is the unique element of $S_2' \cap P_{i(x)}$. Grouping passing rows by $y_x$ bijects the distinct decoded $y$'s with the parts $i \in \mathcal{R} \setm \mathcal{F}$ satisfying $|S_1 \cap P_i| \ge 1$ and $|S_2 \cap P_i| = 1$. Appending $(x^*(y), y)$ for each such $y$ in $\prec$-order preserves the Round Invariant deterministically.
\end{itemize}
At Step~3(c), filtering $(U_1,U_2)$ by $\phi_1, \phi_2$ removes precisely $\bigsqcup_{i \in \mathcal{F}} (I_1 \cap P_i)$ from $U_1$ and $\bigsqcup_{i \in \mathcal{F}} (I_2 \cap P_i)$ from $U_2$, preserving the Pass Invariant with $\mathcal{R}_{t+1} = \mathcal{R}_t \setm \mathcal{F}$. Upon halting ($U_1 = \varnothing$), $\mathcal{R}_\tau = \varnothing$, certifying $(T_1^{\mathrm{all}}, T_2^{\mathrm{all}})$ with zero error as an exact matched transversal of all $k$ parts.

\medskip\noindent\textbf{Phase 1: Conditional cost, termination, randomness, and time.}
Fix $t \ge 0$. Each active pass $u$ draws $B_{\mathrm{pass}}^{(u)} = 2m_u \sum_{j=0}^{\lfloor\log_2 m_u\rfloor} 38(j+2)(j+1)$ fair bits ($0$ if $m_u = 0$), and all adaptive queries within a round are deterministic given $(U_1,U_2,T_1,T_2,S_1,S_2)$. Thus the pre-pass bit count $N_t$ is a bounded stopping time, making the stopped $\sigma$-algebra $\mathcal{H}_t$ finite with $U_1, U_2, \mathcal{R}_t, m_t$ $\mathcal{H}_t$-measurable and the remaining tape independent of $\mathcal{H}_t$. Condition on $\mathcal{H}_t$ on $\{m_t > 0\}$, writing $m' = m_t$ and $\mathcal{R} = \mathcal{R}_t$. Index pass-$t$ rounds by $s = 1,2,\ldots$, and let $\mathcal{G}_{t,s}$ be generated by $\mathcal{H}_t$ and the random bits of rounds $1,\ldots,s-1$. By the Round Invariant, $\mathcal{F}_{t,s} \subseteq \mathcal{R}$ is $\mathcal{G}_{t,s}$-measurable, whereas conditionally given $\mathcal{H}_t$, $(S_1,S_2)$ in round $s$ is independent of $\mathcal{G}_{t,s}$ (with $S_1 \subseteq U_1, S_2 \subseteq U_2$ independent $p$-subsamples).

\emph{Survival probability after a part's dyadic scale.}
Fix any $i \in \mathcal{R}$. Since $1 \le b_i \le m'$, its dyadic scale $j^* := \lfloor\log_2 b_i\rfloor$ lies in $\{0,\ldots,\lfloor\log_2 m'\rfloor\}$, and $b^* := 2^{j^*}$ satisfies $b^* \le b_i \le 2b^* - 1$. In any round $s$ at scale $b^*$ (with $p = 1/(2b^*)$), on the event $\{i \notin \mathcal{F}_{t,s}\}$, part $i$ is discovered whenever $|S_1 \cap P_i| \ge 1$ and $|S_2 \cap P_i| = 1$. By conditional independence of $S_1, S_2$ from each other and from $\mathcal{G}_{t,s}$ given $\mathcal{H}_t$, and using $1 - u \le e^{-u}$,
\begin{align*}
  \Prob\bigl[|S_1 \cap P_i| \ge 1 \mid \mathcal{G}_{t,s}\bigr]
  &= 1 - (1-p)^{b_i} \;\ge\; 1 - \Bigl(1 - \frac{1}{2b^*}\Bigr)^{b^*} \;\ge\; 1 - e^{-1/2}, \\
  \Prob\bigl[|S_2 \cap P_i| = 1 \mid \mathcal{G}_{t,s}\bigr]
  &= b_i p (1-p)^{b_i-1} \;\ge\; \frac{1}{2}\Bigl(1 - \frac{1}{2b^*}\Bigr)^{2b^*-2} \;>\; \frac{1}{2e}.
\end{align*}
The last strict inequality is immediate for $b^*=1$ (where $(1-\frac{1}{2})^0 = 1 > e^{-1}$), and for $b^* \ge 2$ follows from $\ln(1-u) = -\ln(1 + \frac{u}{1-u}) \ge -\frac{u}{1-u}$ ($0 < u < 1$), which gives
\[
  (2b^*-2)\ln\Bigl(1 - \frac{1}{2b^*}\Bigr) \;\ge\; -\frac{2b^*-2}{2b^*-1} \;>\; -1.
\]
Hence on $\{i \notin \mathcal{F}_{t,s}\}$, part $i$ is discovered in round $s$ with conditional probability at least $(1 - e^{-1/2})/(2e) > 0.0723 > 1/14$. Applying the tower property inductively across the $\rho_{b^*} = 38(j^*+2)$ rounds at scale $b^*$, using $(13/14)^{38} < 0.06 < 1/16$ and $b_i < 2b^*$, we obtain
\begin{equation}\label{eq:survival}
  \Prob\bigl[i\text{ undiscovered after scale } b^*(i) \mid \mathcal{H}_t\bigr]
  \;\le\; \left(\frac{13}{14}\right)^{38(j^*+2)}
  \;<\; \frac{1}{16^{j^*+2}}
  \;=\; \frac{1}{16(2b^*)^4}
  \;<\; \frac{1}{16\,b_i^4}.
\end{equation}

\emph{Conditional expected cost of a round.}
Let $Q_{t,s}$ be the number of rank queries made in round $s$ at scale $b = 2^j$. Filtering (Step~3(b)2) costs $|S_1| + |S_2|$ queries. In Step~3(b)3:
\begin{itemize}
  \item If $S_1' = \varnothing$ or $S_2' = \varnothing$, it makes $0$ queries.
  \item If $|S_2'| = 1$, direct singletons make $|S_1'| \le |S_1|$ queries.
  \item If $|S_2'| \ge 2$ in Case~A ($|S_1'| < \sqrt{|S_2'|}$), direct singletons make $2L|S_1'| < 2\lceil\log_2|S_2'|\rceil\sqrt{|S_2'|}$ queries. For every integer $u \ge 2$, $\lceil\log_2 u\rceil < 2\sqrt{u}$: for $u \in \{2,3\}$ this is immediate, and for $u \ge 4$ applying $\ln(\sqrt{u}/2) \le \sqrt{u}/2 - 1$ yields $\log_2 u < \frac{1}{\ln 2}\sqrt{u} < \frac{3}{2}\sqrt{u}$ and $1 \le \frac{1}{2}\sqrt{u}$. Hence Case~A uses fewer than $4|S_2'| \le 4|S_2|$ queries.
  \item If $|S_2'| \ge 2$ in Case~B ($|S_1'| \ge \sqrt{|S_2'|}$), then $\log_2|S_2'| \le 2\log_2|S_1'| < 2\lceil\log_2(2+|S_1'|)\rceil \in \mathbb{Z}$, so $L = \lceil\log_2|S_2'|\rceil \le 2\lceil\log_2(2+|S_1'|)\rceil$ and $2L \le 4\lceil\log_2(2+|S_1'|)\rceil$. Thus the $2L$ requests fit into at most $4$ batches of length at most $\lceil\log_2(2+|S_1'|)\rceil$. Letting $C_{\mathrm{PR}} \ge 1$ be the absolute constant of Lemma~\ref{lem:parallelread}, these calls use at most $4 C_{\mathrm{PR}}(|S_1'| + e_{G_{N'}}(S_1'))$ rank queries.
\end{itemize}
Setting the absolute constant $C_0 := \max\{5, 1 + 4 C_{\mathrm{PR}}\}$, we have the pointwise bound $Q_{t,s} \le C_0(|S_1| + |S_2| + e_{G_{N'}}(S_1'))$.
Now take $\E[\,\cdot \mid \mathcal{H}_t]$. Clearly $\E[|S_1| + |S_2| \mid \mathcal{H}_t] = 2m'p = m'/b$. For the edge term, taking $\E[\,\cdot \mid \mathcal{G}_{t,s}]$ in~\eqref{eq:edge-pointwise} uses the $\mathcal{G}_{t,s}$-measurability of $\ind_{\{i \notin \mathcal{F}_{t,s}\}}$ and the conditional independence of $S_1$ from $\mathcal{G}_{t,s}$ given $\mathcal{H}_t$, giving \mbox{$\E\bigl[\binom{|S_1 \cap P_i|}{2} \mid \mathcal{G}_{t,s}\bigr] = p^2 \binom{b_i}{2} = \frac{1}{4b^2}\binom{b_i}{2}$}. Taking $\E[\,\cdot \mid \mathcal{H}_t]$ by the tower property gives
\[
  \E\bigl[e_{G_{N'}}(S_1') \mid \mathcal{H}_t\bigr]
  \;\le\; \frac{1}{4b^2}\sum_{i \in \mathcal{R}} \Prob[i \notin \mathcal{F}_{t,s} \mid \mathcal{H}_t] \binom{b_i}{2}.
\]
Split the sum according to whether $b_i < 2b$ or $b_i \ge 2b$:
\begin{itemize}
  \item For $b_i < 2b$: $\binom{b_i}{2} < b \cdot b_i$, contributing at most $\frac{1}{4b^2}\sum_{i : b_i < 2b} b \cdot b_i \le \frac{m'}{4b}$.
  \item For $b_i \ge 2b$: since $b$ is a power of two, $b^*(i) = 2^{\lfloor\log_2 b_i\rfloor} \ge 2b > b$, so every round at scale $b^*(i)$ finished strictly before round $s$. By~\eqref{eq:survival}, $\Prob[i \notin \mathcal{F}_{t,s} \mid \mathcal{H}_t] < \frac{1}{16 b_i^4}$, contributing at most
  \[
    \frac{1}{4b^2} \sum_{i : b_i \ge 2b} \frac{1}{16 b_i^4} \cdot \frac{b_i^2}{2}
    = \frac{1}{128 b^2} \sum_{i : b_i \ge 2b} \frac{1}{b_i^2}
    \le \frac{1}{128 b^2} \sum_{i : b_i \ge 2b} \frac{b_i}{(2b)^3}
    \le \frac{m'}{1024 b^5} \;\le\; \frac{m'}{4b}.
  \]
\end{itemize}
Hence $\E[e_{G_{N'}}(S_1') \mid \mathcal{H}_t] \le \frac{m'}{2b}$, and therefore $\E[Q_{t,s} \mid \mathcal{H}_t] \le \frac{3}{2} C_0 \frac{m'}{b}$.

\emph{Pass cost, geometric decay, almost-sure halting, and total expected cost.}
Let $Q_{\mathrm{pass}}^{(t)}$ be the total rank queries executed in pass $t$ (set to $0$ if $m_t = 0$). Summing over $j = 0,\ldots,\lfloor\log_2 m_t\rfloor$ (taking this sum to be empty when $m_t = 0$) and adding the $2m_t$ end-of-pass filtering queries of Step~3(c), using $\sum_{j=0}^\infty (j+2)/2^j = 6$, we obtain
\[
  \E\bigl[Q_{\mathrm{pass}}^{(t)} \mid \mathcal{H}_t\bigr]
  \;\le\; 2m_t + \frac{3}{2} C_0 m_t \sum_{j=0}^{\lfloor\log_2 m_t\rfloor} \frac{38(j+2)}{2^j}
  \;\le\; (2 + 342 C_0)\, m_t.
\]
Furthermore, at the end of pass $t$, every $i \in \mathcal{R}_t$ has had its scale $b^*(i)$ completed, so by~\eqref{eq:survival}, $\Prob[i \in \mathcal{R}_{t+1} \mid \mathcal{H}_t] < 1/(16 b_i^4) \le 1/16$. Thus
\[
  \E[m_{t+1} \mid \mathcal{H}_t] = \sum_{i \in \mathcal{R}_t} b_i \Prob[i \in \mathcal{R}_{t+1} \mid \mathcal{H}_t] \;\le\; \frac{m_t}{16}
\]
(which also holds when $m_t = 0$). Taking expectations and inducting on $t \ge 0$ (with $m_0 = m$) gives $\E[m_t] \le m/16^t$ for all $t \ge 0$.

Let $\tau := \min\{t \ge 0 : m_t = 0\}$ be the number of active passes in Phase~1. Since $m_t$ is a nonnegative integer, Markov's inequality yields
\[
  \Prob[\tau > t] = \Prob[m_t \ge 1] \;\le\; \E[m_t] \;\le\; \frac{m}{16^t} \qquad (t \ge 0).
\]
In particular $\sum_{t=0}^\infty \Prob[\tau > t] < \infty$, so $\tau < \infty$ almost surely. Letting $t_0 := \lfloor\log_{16} m\rfloor \ge 0$ (so $m/16^{t_0+1} < 1$), we obtain
\[
  \E[\tau] = \sum_{t=0}^\infty \Prob[\tau > t]
  \;\le\; (t_0 + 1) + \sum_{t=t_0+1}^\infty \frac{m}{16^t}
  \;<\; \log_{16} m + 1 + \frac{16}{15}
  \;=\; O(\log(m+2)).
\]
Because $Q_{\text{Phase 1}} = \sum_{t=0}^\infty Q_{\mathrm{pass}}^{(t)}$ has nonnegative terms, Tonelli's theorem and the tower property give
\[
  \E[Q_{\text{Phase 1}}]
  = \sum_{t=0}^\infty \E\bigl[\E[Q_{\mathrm{pass}}^{(t)} \mid \mathcal{H}_t]\bigr]
  \;\le\; (2 + 342 C_0)\sum_{t=0}^\infty \frac{m}{16^t}
  = \frac{16}{15}(2 + 342 C_0)\, m = O(n).
\]

\emph{Random bits and expected computation time of Phase 1.}
By the pass bit count defined above, $B_{\mathrm{pass}}^{(t)} = O(m_t \log^3(m+2))$ ($0$ when $m_t = 0$); by Tonelli's theorem and $\sum_{t \ge 0} \E[m_t] \le \frac{16}{15} m$, the expected total number of fair random bits is $O(n\log^3(n+2))$.

For computation time, every active pass executes $\sum_{j=0}^{\lfloor\log_2 m_t\rfloor} 38(j+2) = O(\log^2(n+2))$ rounds. Within each round, subsampling takes $O(n\log(n+2))$ time, filtering takes $O(n^2)$ time, and Step~3(b)3 either makes $O(n)$ singleton queries ($O(n^2)$ time) or invokes Lemma~\ref{lem:parallelread} at most $4$ times on $|S_1'| \le n/2$ rows with $e_{G_{N'}}(S_1') \le \binom{n/2}{2} = O(n^2)$, taking deterministic time $O(n^3)$ per round (charging $O(n)$ time per simulated rank query on $M$); degree-1 decoding takes $O(n\log(n+2))$ time, and end-of-pass filtering takes $O(n^2)$ time. Hence every active pass runs in deterministic worst-case time $T_{\mathrm{pass}}(n) = O(n^3\log^2(n+2))$, so expected Phase~1 time is at most $\E[\tau]\,T_{\mathrm{pass}}(n) = O(n^3\log^3(n+2))$.

\medskip\noindent\textbf{Phase 2 (Deterministic simple-partition finishing).}
Given the exact matched transversal $(T_1^{\mathrm{all}}, T_2^{\mathrm{all}})$ with $(t_1^{(i)}, t_2^{(i)}) \in (I_1 \cap P_i) \times (I_2 \cap P_i)$ ($i \in [k]$, relabeling the parts in list order), Step~4 forms the minor $M_1$ of $M$ and the minor $M_2$ of $M^*$:
\begin{align*}
  M_1 &:= \bigl(M / (D \setm T_1^{\mathrm{all}})\bigr)\res(T_1^{\mathrm{all}} \cup Y)
       \;=\; U_{0,|E_0|} \oplus \bigoplus_{i=1}^k U_{1,\, r_i^*+1}, \\
  M_2 &:= \bigl(M \res (D \cup T_2^{\mathrm{all}})\bigr)^*
       \;=\; U_{0,|E_1|} \oplus \bigoplus_{i=1}^k U_{1,\, r_i+1}.
\end{align*}
Indeed, $M\res(D \cup T_2^{\mathrm{all}}) = U_{|E_1|,|E_1|} \oplus \bigoplus_{i=1}^k U_{r_i, r_i+1}$ has basis $D$ of size $|D|$, so its dual $M_2 = M^* / (Y \setm T_2^{\mathrm{all}})$ has complementary basis $T_2^{\mathrm{all}}$, nonbasis $D$, and rank function $r_{M_2}(S) = |S| + r((D \cup T_2^{\mathrm{all}}) \setm S) - |D|$. Each rank query on $M_1$ or $M_2$ therefore costs a single rank query on $M$.
In $(M_1, T_1^{\mathrm{all}})$, every $y \in E_0$ has $S_y^{M_1} = \varnothing$ and every $y \in Y \cap P_i$ has $S_y^{M_1} = \{t_1^{(i)}\}$. In $(M_2, T_2^{\mathrm{all}})$, every $x \in E_1$ has $S_x^{M_2} = \varnothing$ and every $x \in D \cap P_i$ has $S_x^{M_2} = \{t_2^{(i)}\}$. Both matroids have at most $n$ elements and satisfy $|S_e| \le 1$ for every nonbasis element, so two deterministic calls to Lemma~\ref{lem:additive} recover $E_0$, $E_1$, all $Y_i = Y \cap P_i$, and all $D_i = D \cap P_i$ in $O(n)$ deterministic rank queries and $\poly(n)$ deterministic time (charging $O(n)$ time per simulated query on $M$). Setting $P_i = D_i \cup Y_i$ and $r_i = |D_i|$ returns the exact canonical decomposition~\eqref{eq:canonical}. Summing the costs of Phases~0, 1, and~2 completes the proof of Theorem~\ref{thm:main}. \qed

\section{Concluding Remarks and Open Problems}\label{sec:concluding}

Theorem~\ref{thm:main} settles the worst-input expected rank-query complexity of learning general partition matroids (Las Vegas, hence also constant-error randomized) at the optimum $\Theta(n)$. Two open problems lie outside the present proof:

\begin{enumerate}
  \item \emph{Deterministic worst-case and high-probability linear bounds.} Can mixed-capacity partition matroids be learned in $O(n)$ \emph{deterministic} worst-case rank queries, or in $O(n)$ queries with failure probability $n^{-\omega(1)}$? Our proof uses fresh independent samples $(S_1,S_2)$ to bound $\E[e_{G_{N'}}(S_1')]$ and $O(\log b_i)$ repetitions per scale, yielding a fixed polynomial survival bound $O(b_i^{-4})$ (raising $38$ improves the exponent without giving $n^{-\omega(1)}$ failure at a linear cap); whether derandomization, restarts, or another analysis removes these limits remains open.
  \item \emph{Arbitrary matroid component decomposition in the rank-oracle model.} Aprile and Ronco~\cite[Final remarks]{AR2026} observe that worst-case rank-query component decomposition remains open (noting an $O(n)$ algorithm would answer Chakrabarty and Liao's question), which motivates asking whether arbitrary matroid components can be found in $O(n)$ rank queries. The examples below show where Phase~1's isolation estimate and single-representative test fail for general matroids:
  \begin{itemize}
    \item \emph{Sparse supports (no sampled incidence):} for $b \ge 3$, take the connected, non-uniform cycle matroid of the $2$-connected path square $P_{b+1}^2$ on $\{0,\ldots,b\}$, ordering original path edges $d_j = (j-1,j)$ before chords $y_j = (j-1,j+1)$. Greedy picks the original path basis $D = \{d_1,\ldots,d_b\}$ with $S_{y_j} = \{d_j,d_{j+1}\}$; Phase~0 keeps $I_2 = Y$ and $I_1 = D \setm \{d_t\}$ for the $\prec$-last path edge $d_t$ (side size $b-1$, at most $2b-3$ retained incidences). Contracting $D \setm A$ ($A \subseteq D$) leaves supports $S_y \cap A$. In a fresh unfiltered round at the initial scale (sampling rate $p = 1/(2 \cdot 2^{\lfloor \log_2(b-1) \rfloor}) = \Theta(1/b)$), a nonloop $y \in S_2$ in $N'$ needs both endpoints of some retained incidence; jointly over $(S_1,S_2)$, the probability of any sampled incidence in that round is at most $(2b-3)p^2 = O(1/b)$.
    \item \emph{Single-representative filtering:} when $T_1$ has one basis representative $t_1^{(i)}$ in a discovered component $C_i$, contracting $D \setm T_1$ reduces $C_i$ to rank $1$, so any $y \in Y \cap C_i$ with $t_1^{(i)} \notin S_y$ has $\phi_2(y; T_1) = 0$ and is indistinguishable from an undiscovered component under this filter (on $P_4^2$ with $d_3$ contracted and $(d_1,y_1)$ discovered, $\phi_2(y_2;\{d_1\}) = 0$ while $\phi_1(d_2;\{y_1\}) = 1$, leaving unequal active sides).
  \end{itemize}
\end{enumerate}

\end{document}